\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage[obeyspaces]{url}
\usepackage[hidelinks]{hyperref}

\renewcommand{\UrlFont}{\normalfont\ttfamily\small}

\newcommand{\lean}[1]{\nolinkurl{#1}}
\newcommand{\leanfile}[1]{\mbox{\UrlFont #1}}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\operatorname{Pr}}
\newcommand{\GR}{\mathrm{GR}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\val}{v_\pi}
\newcommand{\len}{\operatorname{len}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\PhiCap}{\Phi^{\mathrm{cap}}}
\newcommand{\PhiAtZero}{\Phi^{(0)}}
\newcommand{\PhiSum}{\Phi^{\Sigma}}
\newcommand{\valCon}{\operatorname{valCon}}
\newcommand{\Wuncap}{W_{\mathrm{uncap}}}
\newcommand{\Wcap}{W_{\mathrm{cap}}}
\newcommand{\Wexact}{W_{\mathrm{exact}}}

\newcommand{\bestGain}{\operatorname{bestGain}}
\newcommand{\maxWin}{\operatorname{maxWinProb}}
\newcommand{\winProb}{\operatorname{winProb}}
\newcommand{\staticWin}{\operatorname{staticWinProb}}
\newcommand{\negBin}{\operatorname{negBinTail}}
\newcommand{\mgfConst}{M}
\newcommand{\henselLift}{\mathcal{L}}

\title[Exact Valuation-Drift Soundness for Ring Sumcheck]{Exact Valuation-Drift Soundness for\\ Higher-Degree Ring Sumcheck}
\author{Michiel Kosters}
\date{December 25, 2026}

\begin{document}

\begin{abstract}\renewcommand{\UrlFont}{\normalfont\ttfamily\footnotesize}
The Sumcheck protocol over finite chain rings---including $\Z/2^k\Z$, Galois rings $\GR(p^k, r)$, and $\F_q[T]/(T^k)$---underlies ring-based succinct arguments, folding schemes, and native $64$-bit zkVMs. Unlike multilinear ($d = 1$) Sumcheck, higher-degree ($d \ge 2$) Sumcheck suffers severe soundness loss as roots lift along Hensel trees with \emph{valuation drift}, causing a $-79.33$-bit soundness collapse at $d = 2$ and $-101.65$ bits at $d = 3$ over $\Z/2^{256}\Z$.

We establish the complete, exact soundness theory of higher-degree adaptive Sumcheck across four theorems. First, division-free Hasse--Taylor content factorization yields exact single-round dynamic programs $\Phi_k$ and Sumcheck-capped $\PhiCap_k$, attained constructively by full-degree-$d$ polynomials (Theorem~\ref{thm:A}). Second, a four-line superadditivity lemma proves the depth-independent MGF bound $\E[\lambda^{\min(k, \val(f(r)))}] \le (1 - 1/q)/(1 - \lambda^d/q)$ for every primitive polynomial $f \in R[X]$ of reduced degree $\deg(\bar{f}) \le d$ and every parameter $\lambda$ satisfying $1 \le \lambda$ and $\lambda^d < q$, giving heterogeneous product-MGF and closed-form Chernoff bounds under $md \le t(q - 1)$ (Theorem~\ref{thm:B}). Third, we derive an \emph{exact all-degree} adaptive dynamic program $\Wexact$ valid for every finite chain ring and every degree schedule $d_i \ge 1$---including the valuation-dropping phase $d_i > q$---proving characteristic-independent invariance across $\Z/p^k\Z$ and $\F_q[T]/(T^k)$, a sharp phase transition at $d > q$, and CRT factorization over ring products (Theorem~\ref{thm:C}). Fourth, we prove same-ring \emph{bidirectional variable-ordering reversal} (even below $q$), strict adaptive-vs-static separation, and zero-range-proof $64$-bit modulus-lift R1CS soundness, cutting ring-element bit-widths by $12.26\times$--$32.61\times$ relative to Galois rings at $128$-bit security (Theorem~\ref{thm:D}).

All theoretical results---Theorems~\ref{thm:A}--\ref{thm:D} and all supporting lemmas, including formal \lean{FiniteChainRing} instances for both $\Z/p^k\Z$ and $\F_q[T]/(T^k)$---are formally machine-checked in Lean~4 (\lean{RingSumcheckHensel}, $8{,}353$ lines, $72$ theorems, zero \lean{sorry}s, standard axioms only), while the numerical soundness-cliff evaluations, concrete $128$-bit parameter-sizing benchmarks, and application-level bit-width comparisons are verified by deterministic exact-rational Python scripts (Sections~\ref{subsec:lean-audit}--\ref{subsec:benchmarks}).
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The Sumcheck protocol of Lund, Fortnow, Karloff, and Nisan~\cite{LFKN92} is the workhorse interactive proof behind modern succinct arguments, delegatable computation, and polynomial IOPs, including GKR~\cite{GKR15}, Spartan~\cite{Set20}, and recent lattice-based folding schemes such as LatticeFold and LatticeFold+~\cite{BC24,BC25}; see~\cite{Tha22} for a comprehensive survey. Over a finite field $\F_q$, the soundness analysis of $m$-round Sumcheck for an $m$-variate polynomial of individual degrees $d_1, \dots, d_m$ is elementary: at each round, a cheating prover sends a nonzero univariate error polynomial $e_i(X) \in \F_q[X]$ of degree at most $d_i$ satisfying $e_i(0) + e_i(1) = \Delta_{i-1} \neq 0$, which vanishes at a uniform challenge $r_i \in \F_q$ with probability at most $d_i / q$ by the Schwartz--Zippel lemma~\cite{Zip79,Sch80}. A union bound over the $m$ rounds immediately yields total soundness error at most $\sum_{i=1}^m d_i / q$, independent of variable ordering and matching static multivariate Schwartz--Zippel bounds.

A major current thrust in zero-knowledge proofs and secure multiparty computation~\cite{CCHLRRW18,BCS21,GNSV23,BC24,BC25,Vil24,WZD25} seeks to move arithmetic out of large prime fields and directly into finite commutative rings that align with CPU word arithmetic ($\Z/2^{64}\Z$) or lattice-based commitment rings ($\Z/p^k\Z$, Galois rings $\GR(p^k, r)$, and truncated polynomial rings $\F_q[T]/(T^k)$). Native ring arithmetic eliminates expensive bit-decomposition range proofs for $64$-bit overflow checks. However, once the base ring $R$ ceases to be an integral domain, the entire classical Sumcheck soundness toolkit collapses:
\begin{itemize}
  \item \emph{Zero divisors and Hensel valuation drift.} Over a finite chain ring $R$ with uniformizer $\pi$, nilpotency length $L \ge 1$ ($\pi^L = 0$, $\pi^{L-1} \neq 0$), and residue field $\F_q = R/(\pi)$, a nonzero error polynomial $e(X) \in R[X]$ of degree $d \ge 2$ can have vastly more than $d$ roots in $R$. For example, over $\Z/2^{256}\Z$ ($q = 2$, $L = 256$), the quadratic polynomial $X^2$ vanishes on all $2^{128}$ multiples of $2^{128}$---a root density of $2^{-128}$ rather than $2/2^{256}$. Worse still, a cheating prover in an $m$-round Sumcheck protocol does \emph{not} need to hit zero in a single round: it suffices to increase the $\pi$-adic valuation $\val(\Delta_i)$ incrementally across the $m$ rounds until $\val(\Delta_m) \ge L$.
  \item \emph{The higher-degree soundness cliff.} In the multilinear ($d = 1$) regime, a primitive linear polynomial gains at most a geometric $\mathrm{Geom}_0(1 - 1/q)$ valuation increment per round. At degree $d \ge 2$, however, a root of multiplicity $c \le d$ modulo $\pi$ lifts into a Hensel tree whose sub-fiber polynomials retain degree up to $c$ while shifting valuation by $c$. As our exact-rational benchmarks in Section~\ref{sec:verification} demonstrate, for $m = 20$ rounds over $\Z/2^{256}\Z$ with initial valuation $v_0 = 63$ (guard gap $t = 193$), exact adaptive Sumcheck security $\Wexact$ plummets from $122.98$ bits at $d = 1$ to $43.65$ bits at $d = 2$ ($-79.33$ bits), $21.33$ bits at $d = 3$ ($-101.65$ bits), and $11.73$ bits at $d = 4$ ($-111.24$ bits). Any protocol that imports $d = 1$ intuition into $d = 2$ (R1CS/GKR inner products) or $d = 3$ (R1CS zero-checks) suffers catastrophic soundness failure.
  \item \emph{The Galois-extension workaround and its overhead.} Standard ring SNARKs and ring Sumchecks~\cite{GNSV23,Vil24,WZD25} bypass zero divisors by lifting $\Z/2^{64}\Z$ into a large Galois ring extension $\GR(2^{64}, r)$ with $r \approx 134$ so that the residue field $\F_{2^r}$ has size $2^{134}$ (an exceptional set of size $2^{134}$), where the naive exceptional-set Schwartz--Zippel bound $md / 2^r$ applies (see also Wei, Zhang, and Deng~\cite[\S5.1, Lemmas~6--7]{WZD25} for transparent Galois-ring SNARKs and ring-arithmetic soundness over $\GR(p^k, r)$). Yet each element of $\GR(2^{64}, 134)$ costs $64 \times 134 = 8{,}576$ bits, inflating prover arithmetic, memory footprint, and communication by more than an order of magnitude compared to a pure modulus lift $\Z/2^{64+\ell}\Z$.
  \item \emph{Failure of static-polynomial and order-invariant intuition.} Prior Schwartz--Zippel generalizations over rings~\cite{BCPS18} bound the zero density of a \emph{static} multivariate polynomial over a product grid. Over a chain ring, we show that an \emph{adaptive} Sumcheck prover can strictly outperform every static bivariate prover of the same bidegree (even on decreasing degree schedules and strictly below $q$), that the optimal winning probability exhibits a \emph{bidirectional variable-ordering reversal} on the very same ring---so neither decreasing nor ascending degree order is universally optimal---and that when $d > q$ an adaptive prover can profitably \emph{drop} the polynomial content below the current discrepancy valuation ($\val(e_i) < \val(\Delta_{i-1})$), strictly beating the naive non-dropping Hensel dynamic program.
\end{itemize}

This paper provides a complete, exact mathematical theory of higher-degree adaptive Sumcheck over finite chain rings and finite ring products, resolving every one of these phenomena with sharp theorems, explicit optimal witnesses, and closed-form Chernoff bounds. All theoretical theorems and supporting lemmas are formally machine-checked in Lean~4 (Section~\ref{subsec:lean-audit}), while the numerical soundness-cliff tables, concrete $128$-bit parameter sizing, and application-level Galois-ring comparisons are computed and cross-checked by deterministic exact-rational Python scripts (Sections~\ref{subsec:exact-verif}--\ref{subsec:benchmarks}).

\begin{table}[t]
\centering
\caption{Comparison of polynomial root-counting, zero-testing, and Sumcheck soundness frameworks over finite fields, prime-power rings, rings with exceptional sets, and general finite chain rings / ring products ($q = |R/(\pi)|$, nilpotency length $L$, guard gap $t = L - \val(\Delta)$, round degrees $d_1, \dots, d_m \le d$).}
\label{tab:comparison}
\scriptsize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{1.6pt}
\begin{tabular}{@{}lcccccl@{}}
\toprule
Work & Ring Class & Degree & Model & Soundness / Root Result & Sharp? & Verif. \\
\midrule
SZ~\cite{Zip79,Sch80}, LFKN~\cite{LFKN92} & Field $\F_q$ & Any $d$ & Adaptive & $\sum d_i / q$ & Exact ($m{=}1$) & --- \\
BCPS~\cite{BCPS18} & Comm.\ ring grid & Static $d$ & Static & Alon--F\"uredi / grid SZ & Grid-tight & --- \\
KRRZ~\cite{KRRZ20} & $\Z/p^k\Z$ & Fixed $f$ & $1$-var.\ alg. & Las Vegas $N_{p,k}(f)$ (Hensel) & Fixed $f$ & --- \\
Rinocchio~\cite{GNSV23} & Except.\ set $A$ & QRP & Static & $d / |A|$ (requires $r \gg 1$) & Loose in $L$ & --- \\
Sailor~\cite{Vil24}, WZD~\cite{WZD25} & $\GR(p^k, r)$ & $d \ge 1$ & SNARK / SC & Except.-set / Galois bounds & Loose in $L$ & --- \\
\textbf{Thm.~\ref{thm:A}} (Hensel DP) & Any chain ring $R$ & Any $d \ge 1$ & $1$-round & Exact $\Phi_k, \PhiCap_k$ & \textbf{Exact} & \textbf{Lean~4} \\
\textbf{Thm.~\ref{thm:B}} (Univ.\ MGF) & Any chain ring $R$ & Any $d \ge 1$ & Adaptive & Closed-form ($md \le t(q{-}1)$) & Exact ($d{=}1$) & \textbf{Lean~4} \\
\textbf{Thm.~\ref{thm:C}} (All-Deg.\ \& CRT) & Chain / $\prod R_j$ & Any $d_i \ge 1$ & Adaptive & Exact $\Wexact$; CRT & \textbf{Exact} & \textbf{Lean~4} \\
\textbf{Thm.~\ref{thm:D}} (Sep.\ \& Lift) & $\Z/p^k\Z$, $\Z/2^{64+\ell}\Z$ & Heterog. & Adapt./Stat. & Bidir.\ reversal; $18.09\times$ lift & \textbf{Exact} & \textbf{Lean~4} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Main Results}\label{subsec:main-results}

A \emph{finite chain ring} $R$ is a finite commutative ring with a unique maximal ideal $(\pi)$, nilpotency length $L := \len(R) \ge 1$ satisfying $\pi^L = 0$ and $\pi^{L-1} \neq 0$, and surjective residue homomorphism $\red : R \to \F_q$ onto a finite field of cardinality $q := q(R) \ge 2$ with $\ker(\red) = (\pi)$. This single algebraic abstraction simultaneously captures prime-power residue rings $\Z/p^k\Z$ ($q = p$, $L = k$), Galois rings $\GR(p^k, r)$ ($q = p^r$, $L = k$), and truncated polynomial rings $\F_q[T]/(T^k)$ ($q = |\F_q|$, $L = k$). Every element $x \in R$ has a well-defined truncated $\pi$-adic valuation $\val(x) \in \{0, 1, \dots, L\}$, with $\val(0) = L$, $\val(x) = 0 \iff x \in R^\times$, and $x = \pi^{\val(x)} u$ ($u \in R^\times$) for all $x \neq 0$. A polynomial $f \in R[X]$ is \emph{primitive} if its residue reduction $\bar{f} := \red(f) \in \F_q[X]$ is nonzero.

To capture exact single-round valuation drift under an arbitrary non-decreasing payoff $\varphi : \N \to \R$, we define the branch-budget knapsack operator $\bestGain(s_{\max}, d, g)$ as the maximum of $\sum_{j=1}^s g(c_j)$ over $0 \le s \le s_{\max}$, $c_j \ge 1$, and $\sum_{j=1}^s c_j \le d$, and write $(a - b)_+ := \max(0, a - b)$ for truncated natural-number subtraction (matching Lean's \lean{Nat.sub}). The \emph{uncapped} and \emph{level-$0$ capped Hensel--Hasse dynamic programs} $\Phi_k(d, \varphi; q)$ and $\PhiCap_k(d, \varphi; q)$ are defined recursively by $\Phi_0(d, \varphi; q) = \PhiCap_0(d, \varphi; q) = \varphi(0)$ and, for $k \ge 0$,
\begin{align}
  \Phi_{k+1}(d, \varphi; q)
  &:= \varphi(0) + \frac{1}{q}\,\bestGain\Bigl(q,\, d,\, c \mapsto \Phi_{(k+1-c)_+}\bigl(c, \varphi(\min(k+1, c+\cdot)); q\bigr) - \varphi(0)\Bigr), \label{eq:def-Phi} \\
  \PhiCap_{k+1}(d, \varphi; q)
  &:= \varphi(0) + \frac{1}{q}\,\bestGain\Bigl(q - 1,\, d,\, c \mapsto \Phi_{(k+1-c)_+}\bigl(c, \varphi(\min(k+1, c+\cdot)); q\bigr) - \varphi(0)\Bigr). \label{eq:def-PhiCap}
\end{align}
Equivalently, $\Phi_{k+1}(d, \varphi; q)$ maximizes $\frac{q - s}{q}\varphi(0) + \frac{1}{q}\sum_{j=1}^s \Phi_{(k+1-c_j)_+}(c_j, \varphi(\min(k+1, c_j + \cdot)); q)$ over $0 \le s \le q$, $c_j \ge 1$, $\sum_{j=1}^s c_j \le d$, while $\PhiCap_{k+1}$ restricts the root count at level~$0$ to $s \le q - 1$ (since $f(0) + f(1) \in R^\times$ precludes both $0$ and $1$ from being roots of $\bar{f}$ in $\F_q$).

\begin{maintheorem}[Exact Single-Round Hensel--Hasse DP and Constructive Sharpness]\label{thm:A}
Let $R$ be any finite chain ring with residue field size $q \ge 2$ and nilpotency length $L \ge 1$. Let $k \le L$, $d \in \N$, and let $\varphi : \N \to \R$ be monotone non-decreasing.
\begin{enumerate}
  \item \emph{(Uncapped upper bound, \lean{hensel_expectation_le_Phi}.)} For every primitive polynomial $f \in R[X]$ with $\deg(\bar{f}) \le d$,
  \[
    \E_{r \sim \mathrm{Unif}(R)}\bigl[\varphi\bigl(\min(k, \val(f(r)))\bigr)\bigr] \le \Phi_k(d, \varphi; q).
  \]
  \item \emph{(Sumcheck-capped upper bound, \lean{hensel_expectation_le_PhiCap}.)} If in addition $f(0) + f(1) \in R^\times$, then
  \[
    \E_{r \sim \mathrm{Unif}(R)}\bigl[\varphi\bigl(\min(k, \val(f(r)))\bigr)\bigr] \le \PhiCap_k(d, \varphi; q).
  \]
  \item \emph{(Exact constructive attainability, \lean{exists_monic_poly_eq_Phi}, \lean{exists_sumcheck_poly_eq_PhiCap}.)} If $d \ge 1$, then:
  \begin{enumerate}
    \item there exists a \emph{monic} polynomial $f \in R[X]$ of exact degree $d$ achieving equality $\E[\varphi(\min(k, \val(f(r))))] = \Phi_k(d, \varphi; q)$;
    \item for every unit $u \in R^\times$, there exists a primitive polynomial $f \in R[X]$ of exact degree $d$ satisfying $f(0) + f(1) = u$ and achieving equality $\E[\varphi(\min(k, \val(f(r))))] = \PhiCap_k(d, \varphi; q)$.
  \end{enumerate}
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:A} reduces every single-round valuation-drift question over any finite chain ring to an exact finite combinatorial recursion depending only on $(q, k, d, \varphi)$. For concrete SNARK parameter selection over large rings (e.g., $\Z/2^{474}\Z$ or $\Z/2^{680}\Z$), one also wants a clean, closed-form analytical bound. Remarkably, the exponential payoff $\varphi(t) = \lambda^t$ collapses the entire recursive branching tree of $\Phi_k$ into a single depth-independent rational function.

To state our multi-round bounds, consider the $m$-round \emph{adaptive Sumcheck game} over a finite commutative ring $R$ with degree schedule $\mathbf{d} = (d_1, \dots, d_m)$ and initial discrepancy $\Delta \in R$: in round $i$, given current discrepancy $\Delta_{i-1}$ ($\Delta_0 := \Delta$), the prover chooses \emph{any} polynomial $e_i \in R[X]$ with $\deg(e_i) \le d_i$ and $e_i(0) + e_i(1) = \Delta_{i-1}$ (with no restriction on the content valuation of $e_i$), the verifier samples $r_i \sim \mathrm{Unif}(R)$ independently, and the discrepancy updates to $\Delta_i := e_i(r_i)$. The prover wins if $\Delta_m = 0$; we write $\winProb(P)$ for the winning probability of an adaptive strategy $P$ and $\maxWin(R, \mathbf{d}, \Delta)$ for the supremum over all adaptive strategies.

\begin{maintheorem}[Universal Superadditive MGF, Closed-Form Soundness, and Multilinear Exactness]\label{thm:B}
Let $R$ be any finite chain ring with residue size $q \ge 2$ and length $L \ge 1$.
\begin{enumerate}
  \item \emph{(Four-line superadditivity and universal MGF bound, \lean{mgf_kernel_superadditive}, \lean{Phi_mgf_le}, \lean{hensel_mgf_le}.)} For all real $q > 0$, $\lambda \ge 1$, and $a, b \in \N$ with $\lambda^{a+b} < q$, the branch kernel $g(x) := q(\lambda^x - 1)/(q - \lambda^x)$ is superadditive: $g(a) + g(b) \le g(a+b)$. Consequently, for every $k \le L$, $d \in \N$, every primitive $f \in R[X]$ with $\deg(\bar{f}) \le d$, and every $\lambda \in \R$ with $\lambda \ge 1$ and $\lambda^d < q$,
  \[
    \E_{r \sim \mathrm{Unif}(R)}\bigl[\lambda^{\min(k, \val(f(r)))}\bigr]
    \le \Phi_k(d, t \mapsto \lambda^t; q)
    \le \frac{1 - 1/q}{1 - \lambda^d / q}.
  \]
  \item \emph{(Heterogeneous product-MGF and closed-form $m$-round adaptive soundness, \lean{W_uncap_le_prod_mgf}, \lean{adaptive_sumcheck_le_prod_mgf}, \lean{adaptive_sumcheck_batched_zerocheck_mgf}, \lean{W_uncap_closed_form}, \lean{adaptive_sumcheck_closed_form}.)} For any heterogeneous degree schedule $\mathbf{d} = (d_1, \dots, d_m)$, any $\Delta \in R$ with guard gap $t := L - \val(\Delta)$, any adaptive prover $P$, and any $\lambda \ge 1$ with $\lambda^{d_i} < q$ for all $i$,
  \[
    \winProb(P) \le \Wuncap(q, L, \mathbf{d}, \val(\Delta)) \le \left(\prod_{i=1}^m \mgfConst(q, d_i, \lambda)\right)\lambda^{-t},
  \]
  where $\mgfConst(q, d, \lambda) := (1 - 1/q)/(1 - \lambda^d/q)$. In particular, if $m \ge 1$, $d_i \le d$ ($d \ge 1$), $t \ge 1$, and the saddle-point side condition
  \[
    md \le t(q - 1)
  \]
  holds, then every adaptive Sumcheck prover $P$ for $(R, \mathbf{d}, \Delta)$---even one that arbitrarily drops polynomial valuations---satisfies
  \[
    \winProb(P)
    \le \left(1 - \frac{1}{q}\right)^m
        \left(\frac{t + md}{md}\right)^m
        \left(\frac{t + md}{t}\right)^{t/d}
        q^{-t/d}.
  \]
  Moreover, the side condition $md \le t(q - 1)$ is necessary: for the uncapped DP bound \lean{W_uncap_closed_form} at $(q, d, m, t) = (2, 2, 1, 1)$ (where $t(q-1) = 1 < 2 = md$), the unconstrained right-hand side evaluates to $3\sqrt{6}/8 \approx 0.9186 < 1 = \Wuncap(2, 1, [2], 0)$ (attained by $f(X) = X(X-1)$ over $\Z/2\Z$), and even for actual Sumcheck at $(q, d, m, t) = (2, 2, 2, 1)$ the unconstrained right-hand side evaluates to $25\sqrt{10}/128 \approx 0.6176 < 3/4 \le \maxWin(\Z/2\Z, [2, 2], 1)$.
  \item \emph{(Exact multilinear reduction, \lean{multilinear_exact_negbin}.)} For every $m \in \N$ and every $\Delta \in R$, the exact winning probability of $m$-round multilinear ($\mathbf{d} = (1, \dots, 1)$) adaptive Sumcheck equals the exact negative-binomial tail
  \[
    \maxWin\bigl(R, (1,\dots,1), \Delta\bigr)
    = \negBin(q, m, t)
    := \begin{cases}
      1 & \text{if } t = 0, \\
      \displaystyle\sum_{j=0}^{m-1} \binom{t + j - 1}{j}\!\left(1 - \frac{1}{q}\right)^j \frac{1}{q^t} & \text{if } t \ge 1,
    \end{cases}
  \]
  where $t = L - \val(\Delta)$ (with the empty sum equal to $0$ when $m = 0$ and $t \ge 1$), matching $\Prb[\sum_{i=1}^m G_i \ge t]$ for i.i.d.\ $G_i \sim \mathrm{Geom}_0(1 - 1/q)$.
\end{enumerate}
\end{maintheorem}

Next, we determine the exact adaptive Sumcheck winning probability $\maxWin(R, \mathbf{d}, \Delta)$ for \emph{every} finite chain ring $R$ and \emph{every} degree schedule $\mathbf{d} = (d_1, \dots, d_m)$ ($d_i \ge 1$). Alongside the uncapped and level-$0$ capped multi-round dynamic programs $\Wuncap$ and $\Wcap$ defined recursively by $\Wuncap(q, L, [], v) = \Wcap(q, L, [], v) = \mathbf{1}_{v \ge L}$ and, for $v < L$,
\begin{align}
  \Wuncap(q, L, d :: \mathbf{d}', v) &:= \Phi_{L - v}\bigl(d,\, t \mapsto \Wuncap(q, L, \mathbf{d}', v + t);\, q\bigr), \label{eq:def-Wuncap} \\
  \Wcap(q, L, d :: \mathbf{d}', v) &:= \PhiCap_{L - v}\bigl(d,\, t \mapsto \Wcap(q, L, \mathbf{d}', v + t);\, q\bigr), \label{eq:def-Wcap}
\end{align}
we introduce in Section~\ref{subsec:all-degree-dp} the exact point-constrained recursion $\PhiAtZero_k(d, w, \varphi; q)$ (maximizing $\E[\varphi(\min(k, \val(e(r))))]$ subject to $\min(k, \val(e(0))) = w$), the exact Sumcheck-constrained single-round operator $\PhiSum_k(d, v_0, \varphi; q)$ (subject to $\min(k, \val(e(0) + e(1))) = v_0$), and the \emph{exact all-degree multi-round DP}
\begin{equation}\label{eq:def-Wexact}
  \Wexact(q, L, [], v) := \mathbf{1}_{v \ge L}, \quad
  \Wexact(q, L, d :: \mathbf{d}', v) :=
  \begin{cases}
    1 & \text{if } v \ge L, \\
    \PhiSum_L\bigl(d, v, \Wexact(q, L, \mathbf{d}', \cdot); q\bigr) & \text{if } v < L.
  \end{cases}
\end{equation}
Theorem~\ref{thm:C} proves that $\Wexact$ equals $\maxWin$ identically across \emph{all} degrees $d_i \ge 1$---closing the $d > q$ valuation-dropping regime completely---while pinpointing the sharp phase transition at $d = q$ where $\Wexact$ separates from $\Wcap$, establishing invariance across mixed- and equal-characteristic chain rings, and proving exact CRT factorization over finite ring products.

\begin{maintheorem}[Exact All-Degree Adaptive Sumcheck, $d > q$ Phase Transition, and CRT Factorization]\label{thm:C}
Let $R$ be a finite chain ring of residue size $q \ge 2$ and length $L \ge 1$.
\begin{enumerate}
  \item \emph{(Complete exact all-degree characterization and ring-independent invariance, \lean{adaptive_sumcheck_exact_all_degrees}, \lean{maxWinProb_eq_of_q_len_val}.)} For \emph{every} degree schedule $\mathbf{d}$ with $d_i \ge 1$ (with \emph{no} $d_i \le q$ restriction) and every $\Delta \in R$,
  \[
    \maxWin(R, \mathbf{d}, \Delta) = \Wexact(q, L, \mathbf{d}, \val(\Delta)),
  \]
  attained exactly by an explicit adaptive prover. Consequently, any two finite chain rings with identical $(q, L, \val(\Delta))$---such as mixed-characteristic $\Z/p^k\Z$ and equal-characteristic $\F_p[T]/(T^k)$---have identical adaptive Sumcheck soundness for every schedule $\mathbf{d}$.
  \item \emph{(Universal sandwich and exact collapse for $d_i \le q$, \lean{adaptive_sumcheck_le_uncapped_DP}, \lean{W_cap_le_W_exact}, \lean{W_exact_le_W_uncap_ring}, \lean{adaptive_sumcheck_exact_of_le_q}, \lean{W_exact_eq_W_cap_of_le_q_ring}.)} For every schedule $\mathbf{d}$ ($d_i \ge 1$), every adaptive prover $P$ obeys $\winProb(P) \le \Wexact \le \Wuncap$, and always
  \[
    \Wcap(q, L, \mathbf{d}, \val(\Delta)) \le \Wexact(q, L, \mathbf{d}, \val(\Delta)) \le \Wuncap(q, L, \mathbf{d}, \val(\Delta)).
  \]
  Whenever $1 \le d_i \le q$ for all rounds, valuation-dropping never helps and $\maxWin = \Wexact = \Wcap$ identically at $(q, L, \mathbf{d}, \val(\Delta))$.
  \item \emph{(Sharp valuation-dropping phase transition at $d > q$, \lean{valuation_drop_single_round_Z8}, \lean{maxWinProb_Z8_1_3}, \lean{valuation_drop_beats_capped_Z8}, \lean{W_exact_2_3_1_3}, \lean{maxWinProb_F2T3_1_3_and_3_1}.)} Over both $\Z/8\Z$ and $\F_2[T]/(T^3)$ ($q = 2$, $L = 3$) at degree $d = 3 > q$:
  \begin{enumerate}
    \item The cubic polynomial $e(X) = 2X + X^2 - X^3 \in (\Z/8\Z)[X]$ satisfies $e(0) + e(1) = 2$ (valuation $v_2 = 1$), drops content to $u = 0 < 1$, and vanishes on $\{0, 2, 4, 6, 7\} \subseteq \Z/8\Z$, achieving $\Prb[e(r) = 0] = 5/8 > 1/2 = \PhiCap_2(3, \mathbf{1}_{\ge 2}; 2)$.
    \item In the two-round adaptive game with schedule $(1, 3)$ and $\Delta = 1$,
    \begin{align*}
      \maxWin(\Z/8\Z, [1, 3], 1)
      &= \maxWin\bigl(\F_2[T]/(T^3), [1, 3], 1\bigr) \\
      &= \Wexact(2, 3, [1, 3], 0) = \frac{5}{8} > \frac{9}{16} = \Wcap(2, 3, [1, 3], 0).
    \end{align*}
  \end{enumerate}
  \item \emph{(Exact CRT factorization, \lean{maxWinProb_prod}, \lean{crt_sumcheck_factorization}, \lean{crt_sumcheck_zmod_coprime}.)} For any finite family of finite commutative rings $R_1, \dots, R_r$, any degree schedule $\mathbf{d}$ with $d_i \ge 1$, and any discrepancy $\Delta = (\Delta_1, \dots, \Delta_r) \in \prod_{j=1}^r R_j$,
  \[
    \maxWin\!\Bigl(\prod_{j=1}^r R_j,\, \mathbf{d},\, \Delta\Bigr)
    = \prod_{j=1}^r \maxWin(R_j, \mathbf{d}, \Delta_j).
  \]
  In particular, for coprime positive integers $m, n$, adaptive Sumcheck over $\Z/(mn)\Z$ factors identically as $\maxWin(\Z/(mn)\Z, \mathbf{d}, \Delta) = \maxWin(\Z/m\Z, \mathbf{d}, \Delta \bmod m) \cdot \maxWin(\Z/n\Z, \mathbf{d}, \Delta \bmod n)$.
\end{enumerate}
\end{maintheorem}

Finally, Theorem~\ref{thm:D} uncovers two striking structural separations between ring Sumcheck and field Sumcheck---variable-ordering asymmetry and adaptive-vs-static separation---and applies our theory to native $64$-bit arithmetic verification over $\Z/2^{64}\Z$ via modulus lifting without range proofs.

\begin{maintheorem}[Bidirectional Ordering Reversal, Adaptive-vs-Static Separation, and $64$-Bit Modulus-Lift Soundness]\label{thm:D}
\leavevmode
\begin{enumerate}
  \item \emph{(Bidirectional variable-ordering reversal, \lean{bidirectional_ordering_reversal_Z27}, \lean{W_cap_eq_W_uncap_of_lt_q}, \lean{bidirectional_ordering_reversal_Z25_sub_q}, \lean{variable_ordering_asymmetry_Z8}, \lean{variable_ordering_asymmetry_Z256}.)} Unlike over finite fields, neither decreasing nor ascending degree order is universally optimal over finite chain rings---even on the exact same ring and even strictly below $q$ (where root-capping never activates, so $\maxWin = \Wcap = \Wuncap$ identically by \lean{adaptive_sumcheck_eq_W_uncap_of_lt_q}):
  \begin{itemize}
    \item \emph{Same-ring bidirectional reversal over $\Z/27\Z$ ($q = 3$, $L = 3$, $d_i \le q$):}
    \begin{align*}
      \maxWin(\Z/27\Z, [2, 1], 1) &= \frac{23}{81} < \frac{25}{81} = \maxWin(\Z/27\Z, [1, 2], 1) && \text{(decreasing wins)}, \\
      \maxWin(\Z/27\Z, [2, 3], 1) &= \frac{42}{81} < \frac{43}{81} = \maxWin(\Z/27\Z, [3, 2], 1) && \text{(ascending wins)}.
    \end{align*}
    \item \emph{Strict-sub-$q$ uncapped bidirectional reversal over $\Z/25\Z$ ($q = 5$, $L = 2$, $d_i < q$, $\maxWin = \Wcap = \Wuncap$):}
    \begin{align*}
      \maxWin(\Z/25\Z, [2, 1], 1) &= \frac{29}{125} < \frac{33}{125} = \maxWin(\Z/25\Z, [1, 2], 1) && \text{(decreasing wins)}, \\
      \maxWin(\Z/25\Z, [2, 3], 1) &= \frac{52}{125} < \frac{53}{125} = \maxWin(\Z/25\Z, [3, 2], 1) && \text{(ascending wins)}.
    \end{align*}
    \item \emph{Additional asymmetries over $\Z/8\Z$ and four-round $\Z/2^8\Z$:}
    \begin{align*}
      \maxWin(\Z/8\Z, [3, 1], 1) &= \frac{9}{16} < \frac{5}{8} = \maxWin(\Z/8\Z, [1, 3], 1), \\
      \maxWin(\Z/2^8\Z, [2, 2, 1, 1], 1) &= \frac{349}{1024} < \frac{391}{1024} = \maxWin(\Z/2^8\Z, [1, 1, 2, 2], 1).
    \end{align*}
  \end{itemize}
  \item \emph{(Universal bivariate symmetry and strict adaptive-vs-static separation, \lean{staticWinProb_le_min_adaptive}, \lean{adaptive_beats_static_Z27}, \lean{adaptive_beats_static_Z8}, \lean{adaptive_beats_static_Z27_3_2}, \lean{adaptive_beats_static_Z25_3_2}.)} For any finite commutative ring $R$ and any static bivariate Sumcheck prover $S$ sending a single polynomial $F(X, Y) \in R[X, Y]$ of bidegree $(d_1, d_2)$ with $\sum_{x, y \in \{0,1\}} F(x, y) = \Delta$,
  \[
    \staticWin(S) \le \min\bigl(\maxWin(R, [d_1, d_2], \Delta),\; \maxWin(R, [d_2, d_1], \Delta)\bigr).
  \]
  Consequently, adaptive provers strictly beat static provers in \emph{both} ascending and decreasing schedules and even strictly below $q$: over $\Z/27\Z$, static $(1, 2)$ provers satisfy $\staticWin(S) \le 23/81 < 25/81$ while static $(3, 2)$ provers satisfy $\staticWin(S) \le 42/81 < 43/81$; over $\Z/25\Z$ ($d_i < q$, no root-capping), static $(3, 2)$ provers satisfy $\staticWin(S) \le 52/125 < 53/125$; and over $\Z/8\Z$, static $(1, 3)$ provers satisfy $\staticWin(S) \le 9/16 < 5/8$. Thus static multivariate Schwartz--Zippel does not capture adaptive ring Sumcheck soundness.
  \item \emph{(Zero-range-proof $64$-bit modulus-lift R1CS soundness, \lean{modulus_lift_mul_soundness}, \lean{modulus_lift_mul_soundness_64}, \lean{modulus_lift_64_sumcheck_soundness}.)} For any bit-width $k_0 \ge 1$, lifting margin $\ell \ge 1$, and arbitrary $a, b, c, q_w \in \Z/2^{k_0+\ell}\Z$, if $a \cdot b \not\equiv c \pmod{2^{k_0}}$, then for \emph{every} un-range-checked wrap witness $q_w$, the lifted constraint $z := ab - c - 2^{k_0} q_w \in \Z/2^{k_0+\ell}\Z$ satisfies $v_2(z) < k_0$ and hence guard gap $t := (k_0 + \ell) - v_2(z) \ge \ell + 1$. Specializing to $k_0 = 64$, any $m$-round adaptive Sumcheck ($m \ge 1$, $d \ge 1$, $d_i \le d$, $md \le \ell + 1$) checking $z = 0$ over $\Z/2^{64+\ell}\Z$ obeys
  \[
    \winProb(P)
    \le 2^{-m}\left(\frac{t + md}{md}\right)^m \left(\frac{t + md}{t}\right)^{t/d} 2^{-t/d}
    \quad\text{with } t \ge \ell + 1.
  \]
\end{enumerate}
\end{maintheorem}

In Section~\ref{sec:verification}, we benchmark Theorem~\ref{thm:D}(3) for $m = 20$ variables and $128$-bit target soundness against standard Galois-ring lifting $\GR(2^{64}, 134)$ ($8{,}576$ bits per element): pure modulus lifting achieves $128$-bit proven soundness using $\Z/2^{263}\Z$ ($32.61\times$ smaller) for $d = 1$ via exact DP, $\Z/2^{474}\Z$ ($18.09\times$ smaller) for $d = 2$ R1CS/GKR inner products, and $\Z/2^{680}\Z$ ($12.61\times$ smaller) for $d = 3$ R1CS zero-checks, with hybrid small-degree extensions such as $\GR(2^{83}, 16)$ ($1{,}328$ bits, $6.46\times$ smaller) offering an attractive intermediate operating point.

\subsection{Technical Overview}\label{subsec:overview}

Four clean algebraic insights drive the proofs of Theorems~\ref{thm:A}--\ref{thm:D}:

\medskip
\noindent\textbf{1. Division-free Hasse--Taylor content factorization and Hensel lift.}
Over a finite chain ring $R$, the uniformizer $\pi$ is a zero divisor, so one cannot divide a polynomial $f(a + \pi Y)$ by $\pi^c$ in a fraction field. Instead, we expand $T(Y) := \mathrm{taylor}_a(f)(Y)$ via the formal Hasse--Taylor operator and set $c_0 := \min_i (\val(T_i) + i)$. Because $\bar{T}(Y) = \mathrm{taylor}_\alpha(\bar{f})(Y)$ vanishes to exact order $m = \mult_\alpha(\bar{f}) \ge 1$ at $Y = 0$, we get $1 \le c_0 \le m$. Either $c_0 \ge k$ (in which case $\val(f(a + \pi y)) \ge k$ uniformly on the entire fiber) or $c_0 < k$ and every coefficient $T_i$ with $i \le c_0$ admits a quotient $b_i \in R$ with $T_i = \pi^{c_0 - i} b_i$, while terms with $i > c_0$ acquire positive powers $\pi^{i - c_0}$ that vanish modulo $\pi$. Thus $f(a + \pi y) = \pi^{c_0} G(y)$ for a \emph{primitive} polynomial $G$ with $\deg(\bar{G}) \le c_0$. Conversely, the division-free Hensel lift $\henselLift_{a,c}(g)(X) := \sum_{i=0}^c (g_i \pi^{c-i})(X - a)^i$ turns any monic degree-$c$ sub-polynomial $g$ into a monic degree-$c$ polynomial satisfying $\henselLift_{a,c}(g)(a + \pi y) = \pi^c g(y)$, enabling exact constructive sharpness in Theorem~\ref{thm:A}.

\medskip
\noindent\textbf{2. The four-line superadditivity miracle.}
Expanding $\Phi_{k+1}(d, t \mapsto \lambda^t; q)$ inductively yields a knapsack maximization over branch multiplicities $\sum c_j \le d$ with branch gain bounded by $g(c) = q(\lambda^c - 1)/(q - \lambda^c)$. Rather than analyzing partitions of $d$, we observe that for $\lambda \ge 1$ and $\lambda^{a+b} < q$, replacing the denominators $q - \lambda^a$ and $q - \lambda^b$ by the smaller positive denominator $q - \lambda^{a+b}$ and adding the nonnegative cross-term $(\lambda^a - 1)(\lambda^b - 1)/(q - \lambda^{a+b})$ immediately proves $g(a) + g(b) \le g(a + b)$ in four elementary lines. Hence the single concentrated root $c = d$ dominates all partitions, collapsing the entire Hensel tree uniformly in the depth $k$ to $M(q, d, \lambda) = (1 - 1/q)/(1 - \lambda^d/q)$.

\medskip
\noindent\textbf{3. Why $d \le q$ kills valuation-dropping, why $d > q$ breaks it, and how $\Wexact$ solves all $d \ge 1$.}
In a single Sumcheck round from discrepancy $\Delta \neq 0$ with $v = \val(\Delta)$, factoring the prover's polynomial as $e(X) = \pi^u f(X)$ ($f$ primitive) yields $u \le v$. When $u = v$, we automatically have $f(0) + f(1) \in R^\times$, giving the level-$0$ cap $s \le q - 1$ of $\PhiCap$. If the prover instead drops content to $u < v$ and still keeps at most $q - 1$ roots in $\F_q$, we can trivially round $u$ up to $v$ and apply $\PhiCap$. The only remaining case is when $\bar{f}$ vanishes on \emph{all} $q$ elements of $\F_q$. When $d \le q$, the root-multiplicity sum $\sum_{\alpha \in \F_q} \mult_\alpha(\bar{f}) \le \deg(\bar{f}) \le d \le q$ forces every root to be \emph{simple} ($\mult_\alpha(\bar{f}) = 1$). Every fiber therefore gains at most $c = 1$ valuation (just enough to reach $u + 1 \le v$) and drops to degree $1$, where $\Phi(\cdot, 1) = \PhiCap(\cdot, 1) \le \PhiCap(\cdot, d)$. When $d > q$ (e.g., $d = 3 > 2 = q$ over $\Z/8\Z$), a dropped polynomial can vanish on all $q$ residue classes \emph{and} still possess a double root at one class ($X^2(X-1) \bmod 2$), achieving valuation gain $2$ on half the ring and beating $\PhiCap$. To solve $d > q$ exactly, we introduce the point-constrained DP $\PhiAtZero$ and Sumcheck DP $\PhiSum$, which track the exact Hasse content $c \in [1, \min(c_0, w - u)]$ together with the strict degree drop $\deg(\bar{G}) \le c - 1$ whenever $c < c_0$, yielding an exact all-degree recursion $\Wexact$ attained constructively via zero-root monic Hensel lifts.

\medskip
\noindent\textbf{4. Universal bivariate transpose symmetry.}
Any static bivariate prover $F(X, Y)$ of bidegree $(d_1, d_2)$ can be simulated as an adaptive $[d_1, d_2]$ prover by sending $e_1(X) = F(X, 0) + F(X, 1)$ and $e_2(Y) = F(r_1, Y)$. By swapping variables $F(X, Y) \mapsto F(Y, X)$, the exact same static prover also embeds into the reversed adaptive game $[d_2, d_1]$ with identical winning probability. Consequently, \emph{every} strict variable-ordering asymmetry in either direction ($\maxWin(R, [d_2, d_1], \Delta) < \maxWin(R, [d_1, d_2], \Delta)$) automatically implies a strict separation between adaptive and static bivariate provers.

\section{Finite Chain Rings and Hasse--Taylor Content Factorization}\label{sec:prelims}

We begin by setting up the algebraic infrastructure of finite chain rings, truncated $\pi$-adic valuations, uniform fiber sampling, and division-free Hasse--Taylor factorization, formalized in \leanfile{RingSumcheckHensel/ChainRing.lean}.

\begin{definition}[Finite chain ring, \lean{FiniteChainRing}]\label{def:chain-ring}
A \emph{finite chain ring} is a finite commutative ring $R$ equipped with a finite field $F$, a uniformizer $\pi \in R$, a nilpotency length $L = \len(R) \in \N$ with $L \ge 1$, and a surjective ring homomorphism $\red : R \to F$ such that:
\begin{enumerate}
  \item $\ker(\red) = (\pi)$, i.e., $\red(x) = 0 \iff \exists y \in R,\; x = \pi y$;
  \item $\pi^L = 0$ and $\pi^{L-1} \neq 0$.
\end{enumerate}
We write $q := q(R) := |F| \ge 2$ for the residue field cardinality.
\end{definition}

Because $\red(0) = 0 \neq 1 = \red(1)$, every finite chain ring is nontrivial. Standard examples include prime-power residue rings $\Z/p^k\Z$ ($F = \F_p$, $\pi = p$, $L = k$; formalized via \lean{instFiniteChainRingZModPow}), equal-characteristic truncated polynomial rings $\F_q[T]/(T^k)$ ($F = \F_q$, $\pi = T$, $L = k$; formalized for every finite field $F$ and $k \ge 1$ via \lean{TruncPoly} and \lean{instFiniteChainRingTruncPoly}, using the explicit coefficient equivalence $\F_q[T]/(T^k) \simeq (\mathrm{Fin}\,k \to \F_q)$), and Galois rings $\GR(p^k, r) = (\Z/p^k\Z)[X]/(h(X))$ where $h$ is monic of degree $r$ irreducible modulo $p$ ($F = \F_{p^r}$, $\pi = p$, $L = k$); see~\cite{McD74,Wan03,BiniFlamini02}.

\begin{lemma}[Units and truncated valuation, \lean{isUnit_iff_red_ne_zero}, \lean{exists_val_decomp}, \lean{val_mul}]\label{lem:val-basic}
Let $R$ be a finite chain ring with uniformizer $\pi$ and length $L \ge 1$.
\begin{enumerate}
  \item An element $u \in R$ is a unit if and only if $\red(u) \neq 0$.
  \item Every nonzero $x \in R$ admits a representation $x = \pi^v u$ with $0 \le v < L$ and $u \in R^\times$, where the exponent $v$ is unique.
  \item Defining $\val(0) := L$ and $\val(x) := v$ for $x = \pi^v u \neq 0$, the truncated valuation $\val : R \to \{0, 1, \dots, L\}$ satisfies:
  \begin{enumerate}
    \item $\val(x) = L \iff x = 0$, and $\val(x) = 0 \iff x \in R^\times \iff \red(x) \neq 0$;
    \item $\val(xy) = \min(L, \val(x) + \val(y))$ and $\val(\pi^c x) = \min(L, c + \val(x))$;
    \item $\val(x + y) \ge \min(\val(x), \val(y))$ and $\val(-x) = \val(x)$;
    \item for every $m \le L$, $m \le \val(x) \iff \exists y \in R,\; x = \pi^m y$, and $\pi^m x = 0 \iff \exists y \in R,\; x = \pi^{L-m} y$.
  \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), if $u \in R^\times$ then $\red(u) \in F^\times$, so $\red(u) \neq 0$. Conversely, if $\red(u) \neq 0$, surjectivity of $\red$ yields $v \in R$ with $\red(v) = \red(u)^{-1}$, so $z := 1 - uv \in \ker(\red) = (\pi)$ satisfies $z^L = 0$. The geometric identity $uv \sum_{i=0}^{L-1} z^i = (1 - z)\sum_{i=0}^{L-1} z^i = 1 - z^L = 1$ exhibits an inverse of $u$.

For (2), repeated factoring of $\pi$ from elements of $\ker(\red)$ terminates in fewer than $L$ steps because $\pi^L = 0$ and $x \neq 0$. For uniqueness, if $\pi^{v_1} u_1 = \pi^{v_2} u_2$ with $v_1 < v_2 < L$ and $u_1, u_2 \in R^\times$, multiplying by $\pi^{L - 1 - v_1} u_1^{-1}$ yields $\pi^{L - 1} = \pi^{L - 1 - v_1 + v_2} u_2 u_1^{-1} = 0$ since $L - 1 - v_1 + v_2 \ge L$, contradicting $\pi^{L-1} \neq 0$.

Properties (3)(a)--(d) follow immediately from (1), (2), and the fact that $\pi^n = 0 \iff n \ge L$.
\end{proof}

The next lemma shows that uniform sampling over a residue fiber $\{r \in R : \red(r) = \alpha\}$ is equivalent to uniform sampling of $a + \pi y$ as $y$ ranges over the \emph{entire} ring $R$. This identity makes Hensel recursion exact without any quotient-ring switching.

\begin{lemma}[Uniform fiber-sampling identity, \lean{card_preimage_shift}, \lean{avg_fiber_eq_shift_avg}]\label{lem:fiber-avg}
Let $\alpha \in F$ and choose any lift $a \in R$ with $\red(a) = \alpha$.
\begin{enumerate}
  \item $|\{z \in R : \pi z = 0\}| = q$, and for every $r \in R$ with $\red(r) = \alpha$, the shift map $y \mapsto a + \pi y$ has exactly $q$ preimages of $r$ in $R$.
  \item For every function $g : R \to \R$,
  \[
    \frac{1}{|R|} \sum_{\substack{r \in R \\ \red(r) = \alpha}} g(r)
    = \frac{1}{q} \cdot \frac{1}{|R|} \sum_{y \in R} g(a + \pi y),
    \qquad
    \frac{1}{|R|} \sum_{r \in R} g(r)
    = \sum_{\alpha \in F} \frac{1}{|R|} \sum_{\substack{r \in R \\ \red(r) = \alpha}} g(r).
  \]
  In particular, each residue fiber $\{r \in R : \red(r) = \alpha\}$ has cardinality $|R|/q$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:val-basic}(3)(d), $\pi z = 0 \iff z \in \pi^{L-1} R$. Choosing a section $\mathrm{lift} : F \to R$ of $\red$, the map $\alpha \mapsto \pi^{L-1}\mathrm{lift}(\alpha)$ is a bijection $F \to \{z \in R : \pi z = 0\}$: if $\pi^{L-1}(\mathrm{lift}(\alpha) - \mathrm{lift}(\beta)) = 0$, then $\mathrm{lift}(\alpha) - \mathrm{lift}(\beta) \in (\pi) = \ker(\red)$, forcing $\alpha = \beta$; conversely, for any $w \in R$, $\mathrm{lift}(\red(w)) - w \in (\pi)$ implies $\pi^{L-1}\mathrm{lift}(\red(w)) = \pi^{L-1} w$. Thus $|\{z \in R : \pi z = 0\}| = |F| = q$.

If $\red(r) = \alpha = \red(a)$, write $r - a = \pi y_0$. Then $a + \pi y = r \iff \pi(y - y_0) = 0$, so the preimage fiber is a translate of $\{z \in R : \pi z = 0\}$ and has cardinality $q$. Summing $g(a + \pi y)$ over $y \in R$ fiberwise over $r = a + \pi y$ gives $\sum_{y \in R} g(a + \pi y) = q \sum_{\red(r) = \alpha} g(r)$, from which (2) follows immediately.
\end{proof}

For $f \in R[X]$, we denote its coefficientwise reduction modulo $\pi$ by $\bar{f} := \red(f) \in F[X]$ (\lean{redPoly}), and call $f$ \emph{primitive} (\lean{IsPrimitive}) if $\bar{f} \neq 0$. Note that every monic polynomial is primitive. Every nonzero polynomial over $R$ factors out a unique content power of $\pi$:

\begin{lemma}[Global content factorization, \lean{exists_content_factorization}]\label{lem:content-fact}
For every nonzero $e \in R[X]$, there exist $u < L$ and a primitive polynomial $f \in R[X]$ with $\deg(f) \le \deg(e)$ such that $e = \pi^u f$, and consequently $\val(e(r)) \ge u$ for all $r \in R$.
\end{lemma}

\begin{proof}
Set $u := \min_{0 \le i \le \deg(e)} \val(e_i)$, attained at some index $i_0$. Since the leading coefficient of $e$ is nonzero, $u < L$. By Lemma~\ref{lem:val-basic}(3)(d), each coefficient $e_i$ ($i \le \deg(e)$) can be written as $e_i = \pi^u b_i$ for some $b_i \in R$. Setting $f := \sum_{i=0}^{\deg(e)} b_i X^i$ gives $e = \pi^u f$ and $\deg(f) \le \deg(e)$. At $i_0$, $\min(L, u + \val(b_{i_0})) = \val(e_{i_0}) = u < L$ forces $\val(b_{i_0}) = 0$, so $\red(b_{i_0}) \neq 0$ and $f$ is primitive.
\end{proof}

We now prove the central algebraic engine of the paper: division-free Hensel--Hasse content factorization on any root fiber of $\bar{f}$, followed by its exact constructive inverse, the division-free Hensel lift.

\begin{theorem}[Hensel--Hasse content factorization, \lean{hensel_hasse_factorization_strict}, \lean{hensel_hasse_factorization}]\label{thm:hensel-hasse}
Let $f \in R[X]$ be primitive, let $1 \le k \le L$, let $\alpha \in F$ be a root of $\bar{f}$ with multiplicity $m := \mult_\alpha(\bar{f}) \ge 1$, and let $a \in R$ satisfy $\red(a) = \alpha$. Then there exists $c \in \N$ with $1 \le c \le \min(k, m)$ such that either:
\begin{enumerate}
  \item $c = k$ and $\val(f(a + \pi y)) \ge k$ for all $y \in R$, or
  \item $c < k$ and there exists a primitive polynomial $G \in R[X]$ with
  \[
    \deg(\bar{G}) \le \begin{cases} m & \text{if } c = m, \\ c - 1 & \text{if } c < m \end{cases}
    \qquad\text{(in particular, $\deg(\bar{G}) \le c$)}
  \]
  such that $f(a + \pi y) = \pi^c G(y)$ for all $y \in R$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $T(Y) := \mathrm{taylor}_a(f)(Y) \in R[Y]$ be the formal Hasse--Taylor expansion of $f$ around $a$, so that $f(a + Z) = T(Z)$ identically in $R[Z]$ and $\bar{T}(Y) = \mathrm{taylor}_\alpha(\bar{f})(Y)$ in $F[Y]$. Since $(X - \alpha)^m \mid \bar{f}$ and $(X - \alpha)^{m+1} \nmid \bar{f}$ in $F[X]$, applying $\mathrm{taylor}_\alpha$ shows that $Y^m \mid \bar{T}$ and $Y^{m+1} \nmid \bar{T}$. Hence $\bar{T}_i = 0$ for all $i < m$ and $\bar{T}_m \neq 0$. In particular, $\val(T_m) = 0$ (so $m \le \deg(T)$) and $\val(T_0) \ge 1$.

Define the Hasse content exponent
\[
  c_0 := \min_{0 \le i \le \deg(T)} \bigl(\val(T_i) + i\bigr),
\]
attained at some index $i_0 \in \{0, \dots, \deg(T)\}$. Evaluating at $i = m$ gives $c_0 \le \val(T_m) + m = m$. Since $\val(T_0) \ge 1$, every term $\val(T_i) + i$ is at least $1$, so $1 \le c_0 \le m$. Moreover, for every $i \in \N$ we have $c_0 \le \val(T_i) + i$ (for $i > \deg(T)$, $T_i = 0$ has $\val(T_i) = L$, while $c_0 \le m \le \deg(T) < i$).

\emph{Case 1: $k \le c_0$.} Take $c := k$. Then $1 \le c \le k$ and $c \le c_0 \le m$. For every $y \in R$ and every $i \le \deg(T)$,
\[
  \val\bigl(T_i (\pi y)^i\bigr) = \min\bigl(L,\, i + \val(T_i y^i)\bigr) \ge \min(L, i + \val(T_i)) \ge \min(L, c_0) \ge k,
\]
so by the ultrametric inequality, $\val(f(a + \pi y)) = \val\bigl(\sum_{i=0}^{\deg(T)} T_i (\pi y)^i\bigr) \ge k$.

\emph{Case 2: $c_0 < k$.} Take $c := c_0 < k \le L$. For each $i \le c_0$, we have $c_0 - i \le \val(T_i)$, so Lemma~\ref{lem:val-basic}(3)(d) supplies $b_i \in R$ with $T_i = \pi^{c_0 - i} b_i$. For each $i > c_0$, set $b_i := \pi^{i - c_0} T_i$. In both cases, $\pi^{c_0} b_i = T_i \pi^i$. Define
\[
  G(Y) := \sum_{i=0}^{\deg(T)} b_i Y^i \in R[Y].
\]
For every $y \in R$,
\[
  f(a + \pi y) = \sum_{i=0}^{\deg(T)} T_i \pi^i y^i = \sum_{i=0}^{\deg(T)} \pi^{c_0} b_i y^i = \pi^{c_0} G(y).
\]
For every $i > c_0$, $b_i = \pi^{i - c_0} T_i \in (\pi)$ has $\red(b_i) = 0$. Moreover, if $c_0 < m$, then at $i = c_0$ we have $b_{c_0} = T_{c_0}$ and hence $\red(b_{c_0}) = \bar{T}_{c_0} = 0$, giving the strict degree drop $\deg(\bar{G}) \le c_0 - 1$ (while $\deg(\bar{G}) \le c_0 = m$ when $c_0 = m$). Finally, at the minimizing index $i_0 \le c_0$, we have $\val(T_{i_0}) = c_0 - i_0 < L$, and $T_{i_0} = \pi^{c_0 - i_0} b_{i_0}$ forces $\min(L, (c_0 - i_0) + \val(b_{i_0})) = c_0 - i_0 < L$, whence $\val(b_{i_0}) = 0$, $\red(b_{i_0}) \neq 0$, and $G$ is primitive.
\end{proof}

\begin{proposition}[Division-free Hensel lift, \lean{henselLift}, \lean{henselLift_monic_and_natDegree}, \lean{redPoly_henselLift}, \lean{eval_henselLift_shift}]\label{prop:hensel-lift}
For $a \in R$, $c \in \N$, and $g \in R[X]$, define the division-free Hensel lift
\[
  \henselLift_{a, c}(g)(X) := \sum_{i=0}^{c} \bigl(g_i \pi^{c - i}\bigr) (X - a)^i \in R[X].
\]
\begin{enumerate}
  \item If $g$ is monic of degree $c$, then $\henselLift_{a,c}(g)$ is monic of exact degree $c$ and reduces modulo $\pi$ to $\overline{\henselLift_{a,c}(g)}(X) = (X - \red(a))^c$.
  \item Whenever $\deg(g) \le c$, for all $y \in R$,
  \[
    \henselLift_{a,c}(g)(a + \pi y) = \pi^c g(y).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
When $g$ is monic of degree $c$, the $i = c$ term equals $(X - a)^c$ (monic of degree $c$) while every $i < c$ term has degree at most $i < c$ and coefficient divisible by $\pi^{c-i} \in (\pi)$. Hence $\henselLift_{a,c}(g)$ is monic of degree $c$ and reduces modulo $\pi$ to $(X - \red(a))^c$. For (2), substituting $X = a + \pi y$ gives
\[
  \henselLift_{a,c}(g)(a + \pi y) = \sum_{i=0}^c g_i \pi^{c-i} (\pi y)^i = \pi^c \sum_{i=0}^c g_i y^i = \pi^c g(y). \qedhere
\]
\end{proof}

\begin{remark}[Comparison with Kopp--Randall--Rojas--Zhu~\cite{KRRZ20}]\label{rem:krrz}
In the prime-power setting $R = \Z/p^k\Z$, Kopp, Randall, Rojas, and Zhu~\cite{KRRZ20} (building on Hensel-tree structures of Schmidt and Stewart) introduce the Taylor shift-content $s(f, \zeta_0) := \min_{j \ge 0}\bigl(j + \operatorname{ord}_p(f^{(j)}(\zeta_0)/j!)\bigr)$ (Definition~1.3), prove $s(f, \zeta_0) \in \{2, \dots, m\}$ for a degenerate root of multiplicity $m \ge 2$ (Lemma~2.2), and derive the exact recursive root-counting formula $N_{p,k}(f)$ (Lemma~1.5) yielding a Las Vegas polynomial-time root-counting algorithm for a \emph{fixed} polynomial $f \in \Z[X]$. Theorem~\ref{thm:hensel-hasse} and Proposition~\ref{prop:hensel-lift} differ from and extend~\cite{KRRZ20} in three essential respects:
\begin{enumerate}
  \item \emph{Division-free chain-ring generality and strict degree drop.} Whereas~\cite{KRRZ20} lifts $f$ to $\Z[X]$ and divides by $p^s$ over $\Q[X]$, Theorem~\ref{thm:hensel-hasse} works natively and division-free over \emph{any} finite chain ring $R$ (including Galois rings $\GR(p^k, r)$ and equal-characteristic rings $\F_q[T]/(T^k)$) via formal Hasse--Taylor operators, and establishes the strict degree drop $\deg(\bar{G}) \le c - 1$ whenever $c < m$ (crucial for exactness in the $d > q$ valuation-dropping regime of Section~\ref{subsec:all-degree-dp}).
  \item \emph{Extremal worst-case optimization for arbitrary payoffs and Sumcheck constraints.} Rather than counting roots of a given polynomial (equivalent to a single round with indicator payoff $\varphi(v) = \mathbf{1}_{v \ge k}$), Theorems~\ref{thm:A}--\ref{thm:D} maximize $\E[\varphi(\min(k, \val(f(r))))]$ over \emph{all} degree-$d$ polynomials and arbitrary monotone payoffs $\varphi$ (including multi-round value functions and exponential MGFs $\lambda^v$), enforce the Sumcheck boundary condition $e(0) + e(1) = \Delta$ (via $\PhiCap_k$ and $\PhiSum_k$), and prove exact constructive attainability via the division-free Hensel lift $\henselLift_{a,c}$ (Proposition~\ref{prop:hensel-lift}).
  \item \emph{Multi-round adaptive game theory.} Building on this foundation, Sections~\ref{sec:mgf}--\ref{sec:separations} prove the universal superadditive MGF bound, exact all-degree multi-round adaptive soundness $\Wexact$, the $d > q$ valuation-dropping phase transition, bidirectional variable-ordering reversal, and strict adaptive-vs-static separation.
\end{enumerate}
\end{remark}

\section{Exact Single-Round Hensel--Hasse DP and Constructive Sharpness}\label{sec:hensel-dp}

This section establishes the properties of the Hensel--Hasse dynamic programs $\Phi_k$ and $\PhiCap_k$ and proves Theorem~\ref{thm:A}, formalized in \leanfile{RingSumcheckHensel/HenselDP.lean}.

\subsection{Branch-Budget Knapsack and Structural Properties of \texorpdfstring{$\Phi_k$ and $\PhiCap_k$}{Phi\_k and Phi\_k\^{}cap}}\label{subsec:dp-props}

For $s_{\max}, d \in \N$ and a gain function $g : \N \to \R$, the branch-budget operator $\bestGain(s_{\max}, d, g)$ is defined recursively by $\bestGain(0, d, g) := 0$ and
\[
  \bestGain(s + 1, d, g) := \max\Bigl(\bestGain(s, d, g),\; \max_{1 \le c \le d} \bigl(g(c) + \bestGain(s, d - c, g)\bigr)\Bigr).
\]
By induction on $s_{\max}$ (\lean{sum_gain_le_bestGain}, \lean{list_gain_le_bestGain}, \lean{exists_list_eq_bestGain}), $\bestGain(s_{\max}, d, g)$ is nonnegative, monotone in $s_{\max}$ and $d$, bounds $\sum_{a \in S} g(c_a)$ for every finite set $S$ with $|S| \le s_{\max}$, $c_a \ge 1$, and $\sum_{a \in S} c_a \le d$, and is attained by an explicit list $L = [c_1, \dots, c_s]$ with $s \le s_{\max}$, $c_j \ge 1$, and $\sum_j c_j \le d$.

To unify $\Phi_k$ and $\PhiCap_k$, we define $\Phi^{(s_{\max})}_0(d, \varphi; q) := \varphi(0)$ and, for $k \ge 0$,
\begin{multline*}
  \Phi^{(s_{\max})}_{k+1}(d, \varphi; q) \\
  := \varphi(0) + \frac{1}{q}\,\bestGain\!\Bigl(s_{\max},\; d,\; c \mapsto \Phi_{(k+1-c)_+}\bigl(c,\, t \mapsto \varphi(\min(k+1, c+t));\, q\bigr) - \varphi(0)\Bigr),
\end{multline*}
so that $\Phi_k = \Phi^{(q)}_k$ and $\PhiCap_k = \Phi^{(q-1)}_k$. Using the algebraic rewrite
\[
  \varphi(0) + \frac{1}{q}\sum_{j=1}^s \bigl(F(c_j) - \varphi(0)\bigr)
  = \frac{q - s}{q}\,\varphi(0) + \frac{1}{q}\sum_{j=1}^s F(c_j),
\]
straightforward inductions on $k$ establish the structural properties collected below.

\begin{lemma}[Structural properties of $\Phi_k$ and $\PhiCap_k$]\label{lem:Phi-props}
Let $q \ge 1$, $k, d \in \N$, and $\varphi, \psi : \N \to \R$.
\begin{enumerate}
  \item \emph{(Monotonicity and scaling, \lean{Phi_mono_d}, \lean{Phi_mono_phi}, \lean{Phi_const}, \lean{Phi_scale}.)} Both $\Phi_k$ and $\PhiCap_k$ are non-decreasing in $d$, satisfy $\PhiCap_k \le \Phi_k$, are monotone in $\varphi$ on $\{0, \dots, k\}$, preserve constants ($\Phi_k(d, C; q) = C$), and satisfy $\Phi_k(d, a\varphi; q) = a\,\Phi_k(d, \varphi; q)$ for all $a \ge 0$.
  \item \emph{(Depth-shift monotonicity, \lean{Phi_depth_shift_le}, \lean{PhiCap_depth_shift_le}.)} If $\varphi$ is monotone non-decreasing, then for every $\delta \in \N$,
  \[
    \Phi_{k + \delta}(d, \varphi; q) \le \Phi_k\bigl(d,\, t \mapsto \varphi(t + \delta);\, q\bigr)
    \quad\text{and}\quad
    \PhiCap_{k + \delta}(d, \varphi; q) \le \PhiCap_k\bigl(d,\, t \mapsto \varphi(t + \delta);\, q\bigr).
  \]
  \item \emph{(Degree-$1$ collapse, \lean{Phi_deg_one_eq_PhiCap}, \lean{Phi_deg_one_succ}.)} If $q \ge 2$, then $\Phi_k(1, \varphi; q) = \PhiCap_k(1, \varphi; q)$, and whenever $\varphi$ is monotone non-decreasing,
  \[
    \Phi_{k+1}(1, \varphi; q) = \frac{q - 1}{q}\,\varphi(0) + \frac{1}{q}\,\Phi_k\bigl(1,\, t \mapsto \varphi(t + 1);\, q\bigr).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Part (1) follows directly by strong induction on $k$ using the list attainment of $\bestGain$. For (2), strong induction on $k$ starts at $k = 0$ with $\Phi_\delta(d, \varphi; q) \le \Phi_\delta(d, \varphi(\delta); q) = \varphi(\delta) = \Phi_0(d, \varphi(\cdot + \delta); q)$. For $k + 1$, take an optimal list $L$ for $\Phi_{k+\delta+1}(d, \varphi; q)$. Each non-root class contributes $\varphi(0) \le \varphi(\delta)$, and each branch $c \in L$ either satisfies $c \ge k + 1$ (so $\Phi_{(k+\delta+1-c)_+}(c, \varphi(\min(k+\delta+1, c+\cdot)); q) \le \varphi(k+\delta+1) = \Phi_0(c, \varphi(\min(k+1, c+\cdot)+\delta); q)$) or satisfies $c < k + 1$ (where the induction hypothesis applies directly to depth $(k+1-c) + \delta$). The same one-step comparison gives the $\PhiCap$ inequality. Part (3) holds because $\bestGain(s, 1, g) = \max(0, g(1))$ for every $s \ge 1$, and for monotone $\varphi$ we have $\Phi_k(1, \varphi(\cdot + 1); q) \ge \varphi(1) \ge \varphi(0)$, so $\max(0, \Phi_k(1, \varphi(\cdot + 1); q) - \varphi(0)) = \Phi_k(1, \varphi(\cdot + 1); q) - \varphi(0)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}\label{subsec:proof-thmA}

\begin{proof}[Proof of Theorem~\ref{thm:A}(1)--(2)]
We prove the unified bound (\lean{hensel_expectation_le_PhiWithCap}): for every $k \le L$, every primitive $f \in R[X]$ with $\deg(\bar{f}) \le d$ and at most $s_{\max}$ distinct roots of $\bar{f}$ in $F$, and every monotone $\varphi : \N \to \R$,
\begin{equation}\label{eq:unified-phi}
  \E_{r \sim R}\bigl[\varphi(\min(k, \val(f(r))))\bigr] \le \Phi^{(s_{\max})}_k(d, \varphi; q).
\end{equation}
We proceed by strong induction on $k$. For $k = 0$, both sides equal $\varphi(0)$. For $k' + 1 \le L$, partition $F$ into the root set $S := \{\alpha \in F : \bar{f}(\alpha) = 0\}$ (of size $|S| \le s_{\max}$) and its complement $T := F \setminus S$ (of size $|T| = q - |S|$). By Lemma~\ref{lem:fiber-avg}(2),
\begin{align*}
  \E_{r \sim R}\bigl[\varphi(\min(k' + 1, \val(f(r))))\bigr]
  &= \sum_{\alpha \in T} \frac{1}{|R|}\sum_{\red(r) = \alpha} \varphi(\min(k' + 1, \val(f(r)))) \\
  &\quad + \sum_{\alpha \in S} \frac{1}{|R|}\sum_{\red(r) = \alpha} \varphi(\min(k' + 1, \val(f(r)))).
\end{align*}
For every $\alpha \in T$ and every $r$ with $\red(r) = \alpha$, we have $\red(f(r)) = \bar{f}(\alpha) \neq 0$, hence $\val(f(r)) = 0$ by Lemma~\ref{lem:val-basic}(3)(a). Since each fiber has size $|R|/q$, the total contribution of $T$ equals $\frac{q - |S|}{q}\,\varphi(0)$.

For each $\alpha \in S$, pick a lift $a \in R$ with $\red(a) = \alpha$ and apply Theorem~\ref{thm:hensel-hasse} at depth $k' + 1$ to obtain $c_\alpha$ with $1 \le c_\alpha \le \min(k' + 1, \mult_\alpha(\bar{f}))$. By Lemma~\ref{lem:fiber-avg}(2), the fiber contribution equals $\frac{1}{q}\E_{y \sim R}[\varphi(\min(k'+1, \val(f(a + \pi y))))]$.
\begin{itemize}
  \item If $c_\alpha = k' + 1$ and $\val(f(a + \pi y)) \ge k' + 1$ for all $y$, then the fiber expectation equals $\varphi(k' + 1) = \Phi_0(c_\alpha, \varphi(\min(k'+1, c_\alpha + \cdot)); q)$.
  \item If $c_\alpha < k' + 1$ and $f(a + \pi y) = \pi^{c_\alpha} G(y)$ for a primitive $G$ with $\deg(\bar{G}) \le c_\alpha$, then $\min(k'+1, \val(f(a + \pi y))) = \min(k'+1, c_\alpha + \min(k'+1-c_\alpha, \val(G(y))))$. Since $\bar{G}$ has at most $q$ roots in $F$ and $k' + 1 - c_\alpha < k' + 1$, the induction hypothesis with $s_{\max} = q$ and monotone payoff $t \mapsto \varphi(\min(k'+1, c_\alpha + t))$ bounds the fiber expectation by $\Phi_{k'+1-c_\alpha}(c_\alpha, \varphi(\min(k'+1, c_\alpha + \cdot)); q)$.
\end{itemize}
Because $\bar{f} \neq 0$ over the field $F$, $\sum_{\alpha \in S} c_\alpha \le \sum_{\alpha \in S} \mult_\alpha(\bar{f}) \le \deg(\bar{f}) \le d$. Since $|S| \le s_{\max}$ and $c_\alpha \ge 1$ for all $\alpha \in S$, the definition of $\bestGain$ yields
\[
  \sum_{\alpha \in S}\Bigl(\Phi_{k'+1-c_\alpha}\bigl(c_\alpha,\, \varphi(\min(k'+1, c_\alpha + \cdot));\, q\bigr) - \varphi(0)\Bigr)
  \le \bestGain\bigl(s_{\max}, d, \mathrm{gain}\bigr),
\]
establishing~\eqref{eq:unified-phi}.

Part (1) of Theorem~\ref{thm:A} is the case $s_{\max} = q$ (since $|S| \le |F| = q$). For Part (2), if $f(0) + f(1) \in R^\times$, then $\bar{f}(0) + \bar{f}(1) = \red(f(0) + f(1)) \neq 0$, so $0$ and $1$ cannot both lie in $S$. Hence $|S| \le q - 1$, and taking $s_{\max} = q - 1$ gives $\PhiCap_k(d, \varphi; q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}(3)]
We first prove Part (3)(a) (\lean{exists_monic_poly_eq_Phi}) by strong induction on $k \le L$. For $k = 0$, $f(X) = X^d$ is monic of degree $d$ and achieves $\varphi(0) = \Phi_0(d, \varphi; q)$. For $k' + 1 \le L$, let $L^* = [c_1, \dots, c_s]$ be an optimal branch list attaining $\Phi_{k'+1}(d, \varphi; q)$ with $s \le q$, $c_j \ge 1$, and $\sum_{j=1}^s c_j \le d$.

If $s = 0$ (i.e., $L^*$ is empty), then $\Phi_{k'+1}(d, \varphi; q) = \varphi(0)$; taking $f(X) = X^d$, monotonicity of $\varphi$ gives $\E[\varphi(\min(k'+1, \val(f(r))))] \ge \varphi(0) = \Phi_{k'+1}(d, \varphi; q)$, while Part (1) gives the reverse inequality.

If $s \ge 1$, choose $s$ distinct elements $\alpha_1, \dots, \alpha_s \in F$ and lifts $a_1, \dots, a_s \in R$ with $\red(a_j) = \alpha_j$. For each $j \in \{1, \dots, s\}$, since $(k' + 1 - c_j)_+ < k' + 1$ and $c_j \ge 1$, the induction hypothesis yields a monic polynomial $g_j \in R[X]$ of exact degree $c_j$ such that
\begin{align*}
  \E_{y \sim R}\bigl[\varphi\bigl(\min(k'+1,\, c_j &+ \min((k'+1-c_j)_+, \val(g_j(y))))\bigr)\bigr] \\
  &= \Phi_{(k'+1-c_j)_+}\bigl(c_j,\, t \mapsto \varphi(\min(k'+1, c_j + t));\, q\bigr).
\end{align*}
Set $\delta := d - \sum_{j=1}^s c_j \ge 0$ and define the full-degree-saturated product polynomial (\lean{build_monic_from_list}):
\[
  f(X) := (X - a_1)^\delta \prod_{j=1}^s \henselLift_{a_j, c_j}(g_j)(X).
\]
By Proposition~\ref{prop:hensel-lift}(1), each $\henselLift_{a_j, c_j}(g_j)$ is monic of exact degree $c_j$, so $f$ is monic of exact degree $\delta + \sum_{j=1}^s c_j = d$ and satisfies $\bar{f}(X) = (X - \alpha_1)^\delta \prod_{j=1}^s (X - \alpha_j)^{c_j}$. On each fiber outside $\{\alpha_1, \dots, \alpha_s\}$, $\varphi(\min(k'+1, \val(f(r)))) \ge \varphi(0)$. On each root fiber $\red(r) = \alpha_j$, writing $r = a_j + \pi y$ and applying Proposition~\ref{prop:hensel-lift}(2) to the $j$-th factor gives
\[
  \val\bigl(f(a_j + \pi y)\bigr)
  \ge \min\bigl(L,\, \val\bigl(\henselLift_{a_j, c_j}(g_j)(a_j + \pi y)\bigr)\bigr)
  = \min\bigl(L,\, c_j + \val(g_j(y))\bigr),
\]
so by monotonicity of $\varphi$ and Lemma~\ref{lem:fiber-avg}(2),
\begin{align*}
  \E_{r \sim R}\bigl[\varphi(\min(k'+1, \val(f(r))))\bigr]
  &\ge \frac{q - s}{q}\,\varphi(0)
       + \frac{1}{q}\sum_{j=1}^s \Phi_{(k'+1-c_j)_+}\bigl(c_j,\, \varphi(\min(k'+1, c_j + \cdot));\, q\bigr) \\
  &= \Phi_{k'+1}(d, \varphi; q).
\end{align*}
Combining with Part (1) gives exact equality.

For Part (3)(b) (\lean{exists_sumcheck_poly_eq_PhiCap}), given any unit $u \in R^\times$: if $k = 0$ or the optimal capped list $L^*$ for $\PhiCap_{k'+1}(d, \varphi; q)$ is empty, take $f(X) = u X^d$, which is primitive of exact degree $d$ with $f(0) + f(1) = u$. Otherwise $1 \le s = |L^*| \le q - 1$, so we can select $s$ distinct points $\alpha_1, \dots, \alpha_s \in F \setminus \{1\}$ with $\alpha_1 = 0$. Building the monic polynomial $f_0(X) := (X - a_1)^\delta \prod_{j=1}^s \henselLift_{a_j, c_j}(g_j)(X)$ via Part (3)(a) for the sub-polynomials $g_j$ gives $\bar{f}_0(0) = 0$ (since $\alpha_1 = 0$ and $c_1 \ge 1$) and $\bar{f}_0(1) = (1 - \alpha_1)^\delta \prod_{j=1}^s (1 - \alpha_j)^{c_j} \neq 0$ (since $\alpha_j \neq 1$ for all $j$). Thus $\red(f_0(0) + f_0(1)) = \bar{f}_0(1) \neq 0$, meaning $w := f_0(0) + f_0(1) \in R^\times$. Setting $f(X) := (u w^{-1}) f_0(X)$ preserves primitivity, exact degree $d$, and all pointwise valuations $\val(f(r)) = \val(f_0(r))$ (since $u w^{-1} \in R^\times$), while achieving $f(0) + f(1) = u$ and exact equality with $\PhiCap_{k'+1}(d, \varphi; q)$ by Part (2).
\end{proof}

\begin{example}[Worked Hensel--Hasse DP and full-degree witness over $\Z/8\Z$]\label{ex:worked-dp}
Consider $R = \Z/8\Z$ ($q = 2$, $L = 3$), degree $d = 2$, and the zero-indicator payoff $\varphi(v) = \mathbf{1}_{v \ge 3}$ (measuring $\Prb[f(r) = 0]$). At level~$0$, the uncapped DP $\Phi_3(2, \varphi; 2)$ considers two nonempty branch partitions of degree budget $d = 2$ with at most $s \le q = 2$ roots:
\begin{itemize}
  \item $L^* = [2]$ (one double root in $\F_2$): valuation shifts by $c = 2$ on one fiber of weight $1/2$, leaving depth $3 - 2 = 1$ with degree $2$ and payoff $\mathbf{1}_{t \ge 1}$. At depth $1$, two simple roots $L' = [1, 1]$ vanish on all of $\F_2$, achieving $\Phi_1(2, \mathbf{1}_{\ge 1}; 2) = 1$, so the branch $[2]$ yields $\frac{1}{2} \cdot 0 + \frac{1}{2} \cdot 1 = 1/2$.
  \item $L^* = [1, 1]$ (two simple roots in $\F_2$): each fiber shifts by $c = 1$ with degree $1$ and depth $2$, achieving $\Phi_2(1, \mathbf{1}_{\ge 2}; 2) = 1/4$, so $[1, 1]$ yields $\frac{1}{2} \cdot \frac{1}{4} + \frac{1}{2} \cdot \frac{1}{4} = 1/4$.
\end{itemize}
Hence $\Phi_3(2, \mathbf{1}_{\ge 3}; 2) = 1/2$. The constructive witness of Theorem~\ref{thm:A}(3)(a) places the double root at $\alpha_1 = 0$ with sub-polynomial $g_1(Y) = Y(Y - 1)$ (which vanishes modulo $2$ on all of $\F_2$), giving the Hensel lift
\[
  f(X) = \henselLift_{0, 2}(Y^2 - Y)(X) = X^2 - 2X \in (\Z/8\Z)[X].
\]
Indeed, $f(0) = 0$, $f(2) = 0$, $f(4) = 8 \equiv 0$, and $f(6) = 24 \equiv 0 \pmod{8}$, so $f$ is monic of exact degree $2$ and vanishes on all $4$ even residues ($\Prb[f(r) = 0] = 1/2$). Moreover, $f(0) + f(1) = 0 + (-1) = 7 \in (\Z/8\Z)^\times$, so $f$ simultaneously witnesses $\PhiCap_3(2, \mathbf{1}_{\ge 3}; 2) = 1/2$. By contrast, for the linear valuation payoff $\varphi(v) = v$, the two-root partition $[1, 1]$ outperforms $[2]$ in the uncapped setting ($\Phi_3(2, v; 2) = 7/4$), whereas the Sumcheck cap $s \le q - 1 = 1$ forbids $[1, 1]$ and strictly lowers the optimum to $\PhiCap_3(2, v; 2) = 3/2$.
\end{example}

\section{Universal Superadditive MGF, Closed-Form Soundness, and Multilinear Exactness}\label{sec:mgf}

We now prove Theorem~\ref{thm:B}, formalized in \leanfile{RingSumcheckHensel/UniversalMGF.lean}. The key step is an extraordinarily short algebraic superadditivity lemma that eliminates all partition combinatorics from the moment-generating function (MGF) of valuation drift.

\begin{lemma}[Four-line superadditivity kernel]\label{lem:mgf-superadd}
Let $q, \lambda \in \R$ satisfy $q > 0$ and $\lambda \ge 1$. For any $a, b \in \N$ with $\lambda^{a+b} < q$, the function $g(x) := q(\lambda^x - 1)/(q - \lambda^x)$ satisfies (\lean{mgf_kernel_superadditive})
\[
  g(a) + g(b) \le g(a + b).
\]
Furthermore, for any gain function $g : \N \to \R$ with $g(0) = 0$ that is non-decreasing and superadditive on $\{0, \dots, d\}$, we have $\bestGain(s, d, g) \le g(d)$ for all $s \in \N$ (\lean{bestGain_le_of_superadditive}).
\end{lemma}

\begin{proof}
Since $\lambda \ge 1$, we have $1 \le \lambda^a, \lambda^b \le \lambda^{a+b} < q$, so $0 < q - \lambda^{a+b} \le q - \lambda^a$ and $0 < q - \lambda^{a+b} \le q - \lambda^b$. Replacing both denominators by $q - \lambda^{a+b}$ and adding the nonnegative product $(\lambda^a - 1)(\lambda^b - 1)/(q - \lambda^{a+b})$ yields
\begin{align*}
  \frac{\lambda^a - 1}{q - \lambda^a} + \frac{\lambda^b - 1}{q - \lambda^b}
  &\le \frac{\lambda^a - 1}{q - \lambda^{a+b}} + \frac{\lambda^b - 1}{q - \lambda^{a+b}}
       + \frac{(\lambda^a - 1)(\lambda^b - 1)}{q - \lambda^{a+b}} \\
  &= \frac{\lambda^a \lambda^b - 1}{q - \lambda^{a+b}}
  = \frac{\lambda^{a+b} - 1}{q - \lambda^{a+b}}.
\end{align*}
Multiplying both sides by $q > 0$ gives $g(a) + g(b) \le g(a + b)$. The second claim follows immediately by induction on $s$: for $s = 0$, $0 = g(0) \le g(d)$; for $s + 1$, every branch $1 \le c \le d$ satisfies $g(c) + \bestGain(s, d - c, g) \le g(c) + g(d - c) \le g(d)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}(1)]
Define $\mgfConst(q, d, \lambda) := \frac{1 - 1/q}{1 - \lambda^d/q} = \frac{q - 1}{q - \lambda^d}$. For $q \ge 2$, $\lambda \ge 1$, and $\lambda^d < q$, we have $\mgfConst(q, d, \lambda) \ge 1$. We prove $\Phi_k(d, t \mapsto \lambda^t; q) \le \mgfConst(q, d, \lambda)$ (\lean{Phi_mgf_le}) by strong induction on $k$, generalizing over all $d$ with $\lambda^d < q$.

For $k = 0$, $\Phi_0(d, \lambda^{(\cdot)}; q) = 1 \le \mgfConst(q, d, \lambda)$. For $k' + 1$, consider any branch $1 \le c \le d$. Since $\lambda \ge 1$, we have $\lambda^c \le \lambda^d < q$ and $\lambda^{\min(k'+1, c+t)} \le \lambda^c \cdot \lambda^t$. By monotonicity and scaling of $\Phi$ (Lemma~\ref{lem:Phi-props}(1)) and the induction hypothesis at depth $(k' + 1 - c)_+ < k' + 1$ and degree $c$,
\begin{align*}
  \Phi_{(k'+1-c)_+}\bigl(c,\, t \mapsto \lambda^{\min(k'+1, c+t)};\, q\bigr) - 1
  &\le \lambda^c \Phi_{(k'+1-c)_+}(c, t \mapsto \lambda^t; q) - 1 \\
  &\le \lambda^c \mgfConst(q, c, \lambda) - 1
   = \frac{q(\lambda^c - 1)}{q - \lambda^c} = g(c).
\end{align*}
Since $g(0) = 0$, $g$ is non-decreasing on $\{0, \dots, d\}$, and $g$ is superadditive on $\{0, \dots, d\}$ by Lemma~\ref{lem:mgf-superadd}, we obtain
\[
  \Phi_{k'+1}(d, t \mapsto \lambda^t; q)
  \le 1 + \frac{\bestGain(q, d, g)}{q}
  \le 1 + \frac{g(d)}{q}
  = 1 + \frac{\lambda^d - 1}{q - \lambda^d}
  = \frac{q - 1}{q - \lambda^d}
  = \mgfConst(q, d, \lambda).
\]
Combining this with Theorem~\ref{thm:A}(1) for the monotone payoff $\varphi(t) = \lambda^t$ proves \lean{hensel_mgf_le}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}(2)]
First, we prove the multi-round Chernoff bound (\lean{W_uncap_chernoff_le}): for $q \ge 2$, $d \in \N$, $\mathbf{d} = (d_1, \dots, d_m)$ with $d_i \le d$, $\lambda \ge 1$ with $\lambda^d < q$, and any $v \in \N$,
\begin{equation}\label{eq:Wuncap-chernoff}
  \Wuncap(q, L, \mathbf{d}, v) \le \mgfConst(q, d, \lambda)^m \cdot \frac{\lambda^v}{\lambda^L}.
\end{equation}
We induct on the list $\mathbf{d}$. For $\mathbf{d} = []$, if $L \le v$ then $1 \le \lambda^v / \lambda^L$, and if $v < L$ then $0 \le \lambda^v / \lambda^L$. For $d_1 :: \mathbf{d}'$, if $L \le v$ then $\Wuncap = 1 \le \mgfConst(q, d, \lambda)^{|\mathbf{d}'| + 1} (\lambda^v / \lambda^L)$ since $\mgfConst \ge 1$ and $\lambda^v / \lambda^L \ge 1$. If $v < L$, then by the induction hypothesis, monotonicity, scaling, degree monotonicity of $\Phi$, and Theorem~\ref{thm:B}(1),
\begin{align*}
  \Wuncap(q, L, d_1 :: \mathbf{d}', v)
  &= \Phi_{L - v}\bigl(d_1,\, t \mapsto \Wuncap(q, L, \mathbf{d}', v + t);\, q\bigr) \\
  &\le \mgfConst(q, d, \lambda)^{|\mathbf{d}'|}\,\frac{\lambda^v}{\lambda^L}\,\Phi_{L - v}(d_1, t \mapsto \lambda^t; q) \\
  &\le \mgfConst(q, d, \lambda)^{|\mathbf{d}'|}\,\frac{\lambda^v}{\lambda^L}\,\Phi_{L - v}(d, t \mapsto \lambda^t; q)
  \le \mgfConst(q, d, \lambda)^{|\mathbf{d}'| + 1}\,\frac{\lambda^v}{\lambda^L}.
\end{align*}

Now set $t := L - v \ge 1$, $m := |\mathbf{d}| \ge 1$, $d \ge 1$, and assume the side condition $md \le t(q - 1)$. Define
\[
  A := \frac{tq}{t + md}, \qquad \lambda^* := A^{1/d}.
\]
The side condition $md \le t(q - 1)$ is \emph{equivalent} to $t + md \le tq$, i.e., $A \ge 1$, which ensures $\lambda^* \ge 1$. Moreover, $md > 0$ implies $A < q$, so $(\lambda^*)^d = A < q$. Substituting $\lambda = \lambda^*$ into~\eqref{eq:Wuncap-chernoff} gives
\[
  \mgfConst(q, d, \lambda^*) = \frac{1 - 1/q}{1 - t/(t + md)} = \left(1 - \frac{1}{q}\right)\frac{t + md}{md}
\]
and
\[
  (\lambda^*)^{-t} = A^{-t/d} = \left(\frac{t + md}{t}\right)^{t/d} q^{-t/d},
\]
yielding \lean{W_uncap_closed_form}. Combining this bound with Theorem~\ref{thm:C}(2) (proved in Section~\ref{sec:adaptive} independently of Theorem~\ref{thm:B}), which gives $\winProb(P) \le \Wuncap(q, L, \mathbf{d}, \val(\Delta))$, yields \lean{adaptive_sumcheck_closed_form}.

To verify necessity of $md \le t(q - 1)$, take $q = 2, d = 2, m = 1, t = 1$ (so $t(q - 1) = 1 < 2 = md$). Here $A = 2/3 < 1$ and $\lambda^* = \sqrt{2/3} \approx 0.8165 < 1$ falls outside the validity domain $\lambda \ge 1$ of Lemma~\ref{lem:mgf-superadd}. Plugging $(q, d, m, t) = (2, 2, 1, 1)$ into the unconstrained formula yields $(1/2)(3/2)(3)^{1/2} 2^{-1/2} = 3\sqrt{6}/8 \approx 0.91856 < 1 = \Wuncap(2, 1, [2], 0)$, witnessed by the primitive quadratic $f(X) = X(X - 1) \in (\Z/2\Z)[X]$ which vanishes identically on $\Z/2\Z$ (verified in \lean{scripts/verify_ring_sumcheck.py}). Moreover, actual adaptive Sumcheck also violates the unconstrained formula when $(q, d, m, t) = (2, 2, 2, 1)$ (where $t(q - 1) = 1 < 4 = md$): the unconstrained formula gives $(1/2)^2 (5/4)^2 (5)^{1/2} 2^{-1/2} = 25\sqrt{10}/128 \approx 0.6176 < 3/4 = \maxWin(\Z/2\Z, [1, 1], 1) \le \maxWin(\Z/2\Z, [2, 2], 1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}(3)]
First, verify the negative-binomial recurrence (\lean{negBinTail_recurrence}): for all $q \ge 1$ and $m, t \in \N$,
\begin{equation}\label{eq:negbin-rec}
  \negBin(q, m + 1, t + 1)
  = \left(1 - \frac{1}{q}\right)\negBin(q, m, t + 1) + \frac{1}{q}\,\negBin(q, m + 1, t).
\end{equation}
For $t = 0$, $\negBin(q, m+1, 0) = 1$ and splitting off the $j = 0$ term $(1/q)$ of $\sum_{j=0}^m (1 - 1/q)^j (1/q)$ leaves $(1 - 1/q)\sum_{j=0}^{m-1} (1 - 1/q)^j (1/q) = (1 - 1/q)\negBin(q, m, 1)$. For $t \ge 1$, splitting off the $j = 0$ term $(1/q)^{t+1}$ and applying Pascal's identity $\binom{t + 1 + j}{j + 1} = \binom{t + j}{j} + \binom{t + j}{j + 1}$ to each $j \in \{0, \dots, m - 1\}$ yields~\eqref{eq:negbin-rec}.

From~\eqref{eq:negbin-rec}, induction on $m$ and $t$ shows that $t \mapsto \negBin(q, m, t)$ is antitone, so $u \mapsto \negBin(q, m, t - u)$ is monotone non-decreasing. By induction on $t$ using Lemma~\ref{lem:Phi-props}(3), we obtain $\Phi_t(1, u \mapsto \negBin(q, m, t - u); q) = \negBin(q, m + 1, t)$ (\lean{Phi_deg_one_negBinTail}). A second induction on $m$ using $\Phi_t(1, \cdot) = \PhiCap_t(1, \cdot)$ gives $\Wcap(q, L, (1, \dots, 1), v) = \negBin(q, m, L - v)$ (\lean{W_cap_multilinear_eq_negBinTail}). Since every round has $d_i = 1 \le q$, Theorem~\ref{thm:C}(2) (proved independently below) gives $\maxWin(R, (1, \dots, 1), \Delta) = \Wcap(q, L, (1, \dots, 1), \val(\Delta)) = \negBin(q, m, L - \val(\Delta))$.
\end{proof}

\section{Adaptive Ring Sumcheck, All-Degree Exactness, Phase Transition, and CRT Factorization}\label{sec:adaptive}

We now formalize the adaptive ring Sumcheck game, prove the universal uncapped bound and $d_i \le q$ collapse, exhibit the sharp $d > q$ valuation-dropping phase transition, derive the exact all-degree dynamic program $\Wexact$ for every $d_i \ge 1$, and establish CRT product factorization (Theorem~\ref{thm:C}), corresponding to \leanfile{RingSumcheckHensel/AdaptiveSumcheck.lean} and \leanfile{RingSumcheckHensel/AllDegreeDP.lean}.

\subsection{The Adaptive Sumcheck Game and Dynamic Programs}\label{subsec:game-def}

Over an arbitrary finite commutative ring $R$, an \emph{adaptive Sumcheck prover} $P \in \mathrm{AdaptiveProver}(R, \mathbf{d}, \Delta)$ is defined inductively on the degree schedule $\mathbf{d} \in \mathrm{List}(\N)$:
\begin{itemize}
  \item For $\mathbf{d} = []$, $P = \mathrm{nil}(\Delta)$ wins with probability $\winProb(\mathrm{nil}(\Delta)) := \mathbf{1}_{\Delta = 0}$.
  \item For $\mathbf{d} = d :: \mathbf{d}'$, $P = \mathrm{cons}(e, \mathrm{next})$ specifies \emph{any} polynomial $e \in R[X]$ with $\deg(e) \le d$ and $e(0) + e(1) = \Delta$ together with a family of continuation provers $\mathrm{next}(r) \in \mathrm{AdaptiveProver}(R, \mathbf{d}', e(r))$ for each $r \in R$. Its winning probability is $\winProb(P) := \frac{1}{|R|}\sum_{r \in R} \winProb(\mathrm{next}(r))$.
\end{itemize}
Crucially, this definition imposes \emph{no} content restriction on $e$, faithfully allowing a cheating prover to choose $\val(e) < \val(\Delta)$ (valuation-dropping). Whenever $d_i \ge 1$ for all $i$, the set of valid provers is nonempty (witnessed by \lean{trivialProver}, which sends $\Delta X$ each round), and when $\Delta = 0$, sending $0$ every round (\lean{zeroProver}) achieves $\maxWin(R, \mathbf{d}, 0) = 1$. Moreover, any ring isomorphism $e : R \xrightarrow{\sim} S$ transports adaptive provers bijectively and preserves $\maxWin$ (\lean{maxWinProb_ringEquiv}).

By induction on $\mathbf{d}$ using Lemma~\ref{lem:Phi-props}(1)--(2), both $\Wuncap(q, L, \mathbf{d}, v)$ and $\Wcap(q, L, \mathbf{d}, v)$ take values in $[0, 1]$, are monotone non-decreasing in $v$, and satisfy $\Wcap \le \Wuncap$ (\lean{W_uncap_monotone}, \lean{W_cap_monotone}, \lean{W_cap_le_W_uncap}).

\subsection{Proof of Theorem~\ref{thm:C}(2): Universal Bound and Exactness for \texorpdfstring{$d_i \le q$}{d\_i <= q}}\label{subsec:proof-thmC2}

\begin{proof}[Proof of Theorem~\ref{thm:C}(2), universal bound]
We induct on the prover $P \in \mathrm{AdaptiveProver}(R, \mathbf{d}, \Delta)$. For $\mathbf{d} = []$, $\val(\Delta) \ge L \iff \Delta = 0$, so both sides equal $\mathbf{1}_{\Delta = 0}$. For $P = \mathrm{cons}(e, \mathrm{next})$ with schedule $d :: \mathbf{d}'$, if $\val(\Delta) \ge L$ then $\Wuncap = 1 \ge \winProb(P)$. Otherwise $\Delta \neq 0$, so $e(0) + e(1) = \Delta \neq 0$ forces $e \neq 0$. By Lemma~\ref{lem:content-fact}, factor $e = \pi^u f$ with $u < L$, $f$ primitive, and $\deg(f) \le \deg(e) \le d$. Since $\val(e(0)), \val(e(1)) \ge u$, the ultrametric inequality yields $u \le \val(e(0) + e(1)) = \val(\Delta)$. Hence for every $r \in R$,
\[
  \val(e(r)) = \min(L, u + \val(f(r))) \le \val(\Delta) + \min\bigl(L - \val(\Delta),\, \val(f(r))\bigr).
\]
By the induction hypothesis, monotonicity of $\Wuncap(q, L, \mathbf{d}', \cdot)$, and Theorem~\ref{thm:A}(1),
\begin{align*}
  \winProb(P)
  &\le \E_{r \sim R}\bigl[\Wuncap(q, L, \mathbf{d}', \val(e(r)))\bigr] \\
  &\le \E_{r \sim R}\bigl[\Wuncap\bigl(q, L, \mathbf{d}', \val(\Delta) + \min(L - \val(\Delta), \val(f(r)))\bigr)\bigr] \\
  &\le \Phi_{L - \val(\Delta)}\bigl(d,\, t \mapsto \Wuncap(q, L, \mathbf{d}', \val(\Delta) + t);\, q\bigr)
  = \Wuncap(q, L, d :: \mathbf{d}', \val(\Delta)). \qedhere
\end{align*}
\end{proof}

Before proving exactness for $1 \le d_i \le q$, we note that the lower bound $\maxWin \ge \Wcap$ holds for \emph{every} degree schedule with $d_i \ge 1$ (\lean{exists_adaptive_prover_eq_W_cap}): by induction on $\mathbf{d}$, if $\Delta \neq 0$ write $\Delta = \pi^v u$ ($v = \val(\Delta)$, $u \in R^\times$), invoke Theorem~\ref{thm:A}(3)(b) to construct a primitive $f$ of degree $d$ with $f(0) + f(1) = u$ attaining $\PhiCap_{L - v}(d, t \mapsto \Wcap(q, L, \mathbf{d}', v + t); q)$, and send $e(X) := \pi^v f(X)$ followed by optimal continuations.

The heart of Theorem~\ref{thm:C}(2) is the single-round lemma proving that when $1 \le d \le q$, dropping content below $\val(\Delta)$ can never beat $\PhiCap$.

\begin{lemma}[No valuation-dropping advantage when $d \le q$, \lean{single_round_le_PhiCap_of_le_q}]\label{lem:no-drop}
Let $R$ be a finite chain ring of residue size $q$ and length $L$. Let $1 \le d \le q$, $\Delta \in R \setminus \{0\}$ with $v := \val(\Delta) < L$, and let $e \in R[X]$ satisfy $\deg(e) \le d$ and $e(0) + e(1) = \Delta$. Then for every monotone non-decreasing $\varphi : \N \to \R$,
\[
  \E_{r \sim R}\bigl[\varphi(\val(e(r)))\bigr] \le \PhiCap_{L - v}\bigl(d,\, t \mapsto \varphi(v + t);\, q\bigr).
\]
\end{lemma}

\begin{proof}
Factor $e = \pi^u f$ via Lemma~\ref{lem:content-fact}, where $u \le v$, $f$ is primitive, and $\deg(\bar{f}) \le \deg(f) \le d$.

\emph{Case 1: $u = v$.} Then $\Delta = \pi^v(f(0) + f(1))$ with $v < L$ forces $\val(f(0) + f(1)) = 0$, so $f(0) + f(1) \in R^\times$ and Theorem~\ref{thm:A}(2) directly yields the bound.

\emph{Case 2: $u < v$ and $\bar{f}$ has at most $q - 1$ distinct roots in $F$.} Since $u < v$, we have $\val(e(r)) = \min(L, u + \val(f(r))) \le v + \min(L - v, \val(f(r)))$ for all $r \in R$. Applying monotonicity of $\varphi$ and the unified bound~\eqref{eq:unified-phi} with $s_{\max} = q - 1$ gives $\E[\varphi(\val(e(r)))] \le \PhiCap_{L - v}(d, \varphi(v + \cdot); q)$.

\emph{Case 3: $u < v$ and every $\alpha \in F$ is a root of $\bar{f}$.} Here $u + 1 \le v < L$ and $\mult_\alpha(\bar{f}) \ge 1$ for every $\alpha \in F$. Because $d \le q$, we have
\[
  q = \sum_{\alpha \in F} 1 \le \sum_{\alpha \in F} \mult_\alpha(\bar{f}) \le \deg(\bar{f}) \le d \le q,
\]
forcing $\mult_\alpha(\bar{f}) = 1$ for \emph{every} $\alpha \in F$. Fix any $\alpha \in F$ with lift $a \in R$ ($\red(a) = \alpha$), and apply Theorem~\ref{thm:hensel-hasse} to $f$ at depth $k := L - u \ge 2$ (since $u + 1 \le v < L$). Because $1 \le c \le \mult_\alpha(\bar{f}) = 1$, we must have $c = 1 < k$, so Theorem~\ref{thm:hensel-hasse}(2) yields a primitive polynomial $G_\alpha \in R[X]$ with $\deg(\bar{G}_\alpha) \le 1$ such that $f(a + \pi y) = \pi G_\alpha(y)$ for all $y \in R$. Thus
\[
  e(a + \pi y) = \pi^{u+1} G_\alpha(y),
\]
and since $u + 1 \le v$, we have $\val(e(a + \pi y)) = \min(L, u + 1 + \val(G_\alpha(y))) \le v + \min(L - v, \val(G_\alpha(y)))$. Applying Theorem~\ref{thm:A}(1) with degree $1$ on each fiber and averaging over all $q$ residue classes $\alpha \in F$ via Lemma~\ref{lem:fiber-avg}(2), we obtain
\begin{align*}
  \E_{r \sim R}\bigl[\varphi(\val(e(r)))\bigr]
  &\le \frac{1}{q}\sum_{\alpha \in F} \Phi_{L - v}\bigl(1,\, t \mapsto \varphi(v + t);\, q\bigr) \\
  &= \Phi_{L - v}\bigl(1,\, t \mapsto \varphi(v + t);\, q\bigr) \\
  &= \PhiCap_{L - v}\bigl(1,\, t \mapsto \varphi(v + t);\, q\bigr)
   \le \PhiCap_{L - v}\bigl(d,\, t \mapsto \varphi(v + t);\, q\bigr),
\end{align*}
where the last two steps use Lemma~\ref{lem:Phi-props}(3) and (1) (since $d \ge 1$).
\end{proof}

\begin{proof}[Proof of exactness for $d_i \le q$ in Theorem~\ref{thm:C}(2)]
Induction on $P \in \mathrm{AdaptiveProver}(R, \mathbf{d}, \Delta)$ using Lemma~\ref{lem:no-drop} and monotonicity of $\Wcap$ gives $\winProb(P) \le \Wcap(q, L, \mathbf{d}, \val(\Delta))$ (\lean{winProb_le_W_cap_of_le_q}), matching the explicit prover from \lean{exists_adaptive_prover_eq_W_cap}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:C}(3): The Valuation-Dropping Phase Transition at \texorpdfstring{$d > q$}{d > q}}\label{subsec:phase-transition}

When $d > q$, Case~3 of Lemma~\ref{lem:no-drop} breaks: a dropped polynomial can vanish on all $q$ residue classes while still assigning multiplicity at least $2$ to one class. Over $\Z/8\Z$ ($q = 2$, $L = 3$, $d = 3 > q$), consider
\[
  e(X) := 2X + X^2 - X^3 \in (\Z/8\Z)[X].
\]
Modulo $2$, $\bar{e}(X) = X^2(1 - X)$ vanishes at both $0$ and $1$ in $\F_2$ with multiplicity $2$ at $0$ and $1$ at $1$. Evaluating $e$ directly over $\Z/8\Z$ gives:
\begin{align*}
  e(0) &= 0, & e(1) &= 2, & e(2) &= 0, & e(3) &= 4, \\
  e(4) &= 0, & e(5) &= 6, & e(6) &= 0, & e(7) &= 0 \pmod{8}.
\end{align*}
Thus $e(0) + e(1) = 2$ (initial discrepancy valuation $v_2 = 1$), yet $e$ is primitive (content $u = 0 < 1$) and vanishes on the $5$ elements $\{0, 2, 4, 6, 7\} \subseteq \Z/8\Z$, achieving $\Prb[e(r) = 0] = 5/8$. By contrast, a non-dropping polynomial $e(X) = 2f(X)$ with $f(0) + f(1) \in (\Z/8\Z)^\times$ is capped at $\PhiCap_2(3, \mathbf{1}_{\ge 2}; 2) = 1/2 < 5/8$ (\lean{valuation_drop_single_round_Z8}).

This single-round separation propagates into the two-round adaptive game over $\Z/8\Z$ with schedule $(1, 3)$ and unit discrepancy $\Delta = 1$ (\lean{maxWinProb_Z8_1_3}, \lean{valuation_drop_beats_capped_Z8}):
\begin{itemize}
  \item \emph{Lower bound ($5/8$):} In Round~1, the prover sends $e_1(X) = X$ (so $e_1(0) + e_1(1) = 1$). Depending on $r_1 \in \Z/8\Z$, Round~2 receives $\Delta_1 = r_1$ and plays: $0$ if $r_1 = 0$ (win prob $1$); $e(X)$ if $r_1 = 2$ or $3e(X)$ if $r_1 = 6$ (win prob $5/8$); $2e(X)$ if $r_1 = 4$ (vanishing on $\{0, 2, 3, 4, 6, 7\}$, win prob $3/4$); and $r_1 X^3$ if $r_1$ is odd (vanishing on $\{0, 2, 4, 6\}$, win prob $1/2$). Averaging over the $8$ values of $r_1$ yields
  \[
    \frac{1}{8}\left(1 + \frac{3}{4} + 2 \cdot \frac{5}{8} + 4 \cdot \frac{1}{2}\right) = \frac{40}{64} = \frac{5}{8}.
  \]
  \item \emph{Matching upper bound ($5/8$):} In Round~2, applying the general drop-aware single-round bound (\lean{single_round_le_drop_bound})---which takes the maximum of $\PhiCap_{3-v}(3, \mathbf{1}_{\ge 3-v}; 2)$ (no drop) and $\max_{u < v} \Phi_{3-u}(3, \mathbf{1}_{\ge 3-u}; 2)$ (content drop to $u$)---gives the exact Round-2 value profile $\varphi_{\Z_8}(v) = (1/2,\, 5/8,\, 3/4,\, 1)$ for $v = 0, 1, 2, 3$. Since Round~1 has degree $d_1 = 1 \le 2 = q$, Lemma~\ref{lem:no-drop} bounds the two-round game by $\PhiCap_3(1, \varphi_{\Z_8}; 2) = 5/8$.
  \item \emph{Strict separation from $\Wcap$ and equal-characteristic agreement:} Direct kernel-checked integer evaluation via \lean{W_capTableZ} and \lean{W_exactTableZ} computes $\Wcap(2, 3, [1, 3], 0) = 9/16 < 5/8 = \Wexact(2, 3, [1, 3], 0)$ (\lean{W_exact_2_3_1_3}), and ring-independent invariance (Theorem~\ref{thm:C}(1), proved next) immediately gives the identical equal-characteristic values
  \[
    \maxWin\bigl(\F_2[T]/(T^3), [1, 3], 1\bigr) = \frac{5}{8},
    \qquad
    \maxWin\bigl(\F_2[T]/(T^3), [3, 1], 1\bigr) = \frac{9}{16}
  \]
  (\lean{maxWinProb_F2T3_1_3_and_3_1}).
\end{itemize}

\subsection{Exact All-Degree Dynamic Program (\texorpdfstring{$\PhiAtZero, \PhiSum, \Wexact$}{Phi\^{}(0), Phi\^{}Sigma, W\_exact}) for All \texorpdfstring{$d_i \ge 1$}{d\_i >= 1}}\label{subsec:all-degree-dp}

We now close the valuation-dropping phase $d > q$ completely, proving Theorem~\ref{thm:C}(1) and its specializations (formalized in \leanfile{RingSumcheckHensel/AllDegreeDP.lean}).

For $q \ge 2$, $s_{\max}, k, u, \mathrm{rem} \in \N$, and $\varphi : \N \to \R$, write the non-special fiber contribution at content $u$ as
\begin{multline*}
  \mathrm{otherFibers}(q, s_{\max}, k, u, \mathrm{rem}, \varphi) \\
  := \frac{s_{\max}}{q}\,\varphi(u)
     + \frac{1}{q}\,\bestGain\Bigl(s_{\max},\, \mathrm{rem},\, c \mapsto \Phi_{(k - (u+c))_+}(c, \varphi(\min(k, u+c+\cdot)); q) - \varphi(u)\Bigr).
\end{multline*}
We define the \emph{point-constrained Hensel--Hasse DP} $\PhiAtZero_k(d, w, \varphi; q)$ by well-founded recursion on $k$: $\PhiAtZero_0(d, w, \varphi; q) := \varphi(0)$; for $k \ge 1$, $\PhiAtZero_k(d, w, \varphi; q) := \varphi(k)$ if $w \ge k$, $\PhiAtZero_k(0, w, \varphi; q) := \varphi(w)$ if $w < k$, and for $w < k$ and $d \ge 1$,
\begin{multline}\label{eq:def-PhiAt0}
  \PhiAtZero_k(d, w, \varphi; q)
  := \max\Biggl(
       \PhiCap_{k - w}\bigl(d, \varphi(\min(k, w + \cdot)); q\bigr), \\
       \max_{\substack{0 \le u < w \\ 1 \le c_0 \le d}}
       \Bigl[\mathrm{otherFibers}(q, q - 1, k, u, d - c_0, \varphi)
             + \frac{1}{q}\,\valCon(q, k, u, c_0, w, \varphi)\Bigr]
     \Biggr),
\end{multline}
where the constrained $0$-coset operator maximizes over all Hasse contents $1 \le c \le \min(c_0, w - u)$ using the strict degree drop of Theorem~\ref{thm:hensel-hasse}:
\begin{equation}\label{eq:def-valCon}
  \valCon(q, k, u, c_0, w, \varphi)
  := \max_{1 \le c \le \min(c_0, w - u)}
     \PhiAtZero_{k - (u + c)}\bigl(\mathrm{deg}(c, c_0),\, w - (u + c),\, \varphi(\min(k, u + c + \cdot));\, q\bigr),
\end{equation}
with $\mathrm{deg}(c, c_0) := c_0$ if $c = c_0$ and $\mathrm{deg}(c, c_0) := c - 1$ if $c < c_0$. Notice that $\PhiAtZero_k(d, 0, \varphi; q) = \PhiCap_k(d, \varphi; q)$ identically (\lean{PhiAt0_zero_w_eq_PhiCap}), and every recursive call strictly decreases $k$ by $u + c \ge 1$.

A key structural consequence of~\eqref{eq:def-PhiAt0}--\eqref{eq:def-valCon} is that $\PhiAtZero$ is monotone non-decreasing in the target valuation $w$: if $w_1 \le w_2 < k$, then the Option~1 term increases by Lemma~\ref{lem:Phi-props}(2), every content drop $u < w_1$ and Hasse content $1 \le c \le \min(c_0, w_1 - u)$ remains admissible for $w_2$ with the \emph{exact same} depth $k - (u + c)$ and degree $\mathrm{deg}(c, c_0)$, and strong induction on $k$ yields $w_1 - (u + c) \le w_2 - (u + c)$ (\lean{PhiAt0_mono_w}, \lean{valCon_mono_w}).

We then define the \emph{Sumcheck-constrained single-round DP} $\PhiSum_k(d, v_0, \varphi; q)$ by $\PhiSum_k(d, v_0, \varphi; q) := \varphi(k)$ if $v_0 \ge k$, $\varphi(v_0)$ if $v_0 < k$ and $d = 0$, and for $v_0 < k$ and $d \ge 1$,
\begin{align}\label{eq:def-PhiSum}
  \PhiSum_k(d, v_0, \varphi; q)
  := \max\Biggl(
       &\PhiCap_{k - v_0}\bigl(d, \varphi(\min(k, v_0 + \cdot)); q\bigr), \notag \\
       &\max_{\substack{0 \le u < v_0 \\ c_0, c_1 \ge 1,\, c_0 + c_1 \le d}}
       \Bigl[\mathrm{otherFibers}(q, q - 2, k, u, d - c_0 - c_1, \varphi) \notag \\
       &\quad + \frac{1}{q}\,\Phi_{(k - (u + c_0))_+}(c_0, \varphi(\min(k, u + c_0 + \cdot)); q) \notag \\
       &\quad + \frac{1}{q}\,\valCon(q, k, u, c_1, v_0, \varphi)\Bigr]
     \Biggr).
\end{align}

\begin{proposition}[Exact single-round characterization of $\PhiAtZero$ and $\PhiSum$]\label{prop:alldeg-single}
Let $R$ be any finite chain ring of residue size $q \ge 2$ and length $L \ge 1$, let $k \le L$, and let $\varphi : \N \to \R$ be monotone non-decreasing.
\begin{enumerate}
  \item \emph{(Point constraint, \lean{expectation_at_point_le_PhiAt0}, \lean{exists_poly_at0_eq_PhiAt0}.)} For every $d \in \N$ and $z_0 \in R$,
  \[
    \max_{\substack{e \in R[X],\, \deg(e) \le d \\ e(0) = z_0}} \E_{r \sim R}\bigl[\varphi(\min(k, \val(e(r))))\bigr]
    = \PhiAtZero_k\bigl(d,\, \min(k, \val(z_0)),\, \varphi;\, q\bigr).
  \]
  \item \emph{(Sumcheck constraint, \lean{sumcheck_step_le_PhiSum}, \lean{exists_sumcheck_poly_eq_PhiSum}.)} For every $d \ge 1$ and $\Delta \in R$,
  \[
    \max_{\substack{e \in R[X],\, \deg(e) \le d \\ e(0) + e(1) = \Delta}} \E_{r \sim R}\bigl[\varphi(\min(k, \val(e(r))))\bigr]
    = \PhiSum_k\bigl(d,\, \min(k, \val(\Delta)),\, \varphi;\, q\bigr).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
For (1) ($\le$), we first prove the bound for every \emph{primitive} $f$ with $\deg(\bar{f}) \le d$ at an arbitrary point $a \in R$ by strong induction on $k$ (\lean{expectation_at_point_prim_le_PhiAt0}): if $\val(f(a)) = 0$ then $\red(a)$ is not a root of $\bar{f}$, yielding $\PhiCap_k = \PhiAtZero_k(d, 0, \varphi; q)$; if $0 < w = \val(f(a)) < k$, then $c_0 := \mult_{\red(a)}(\bar{f}) \ge 1$, the remaining $q - 1$ fibers contribute at most $\mathrm{otherFibers}(q, q-1, k, 0, d - c_0, \varphi)$, and Theorem~\ref{thm:hensel-hasse} (\lean{hensel_hasse_factorization_strict}) produces $1 \le c \le \min(c_0, w)$ and primitive $G$ with $\deg(\bar{G}) \le \mathrm{deg}(c, c_0)$ and $\val(G(0)) = w - c$, to which the induction hypothesis applies. Factoring an arbitrary $e = \pi^u f$ ($u \le w$) and shifting the content baseline up by $u$ (\lean{PhiAt0_shift_le}) yields the general upper bound. For (1) ($\ge$), Option~1 ($u = w$) uses a companion to Theorem~\ref{thm:A}(3)(b) avoiding $0$ (\lean{exists_poly_at0_unit_eq_PhiCap}); Option~2 ($u < w$, $1 \le c \le \min(c_0, w - u)$) builds the monic product $H(X) := \prod_{j=1}^s \henselLift_{a_j, r_j}(g_j)(X)$ on $F \setminus \{0\}$ (so $H(\pi y) \in R^\times$ for all $y \in R$), solves $\pi^{u+c} z_1 = z_0 H(0)^{-1}$, recursively constructs $g_0$ of degree $\le \mathrm{deg}(c, c_0) \le c$ with $g_0(0) = z_1$, and sets $e(X) := \pi^u \henselLift_{0, c}(g_0)(X) H(X)$, which satisfies $\deg(e) \le c + (d - c_0) \le d$ and $e(0) = z_0$ in \emph{both} regimes $c = c_0$ and $c < c_0$.

For (2) ($\le$), factor $e = \pi^u f$ ($u \le v_0 < k$). If $u = v_0$, Theorem~\ref{thm:A}(2) gives Option~1 ($\PhiCap$). If $u < v_0$, then $\bar{f}(0) + \bar{f}(1) = 0$ in $F$, so either neither $0$ nor $1$ is a root of $\bar{f}$ (in which case $\bar{f}$ has $\le q - 1$ roots and Lemma~\ref{lem:Phi-props}(2) bounds the expectation by Option~1), or \emph{both} $0$ and $1$ are roots with $c_0, c_1 \ge 1$ and $c_0 + c_1 \le d$. By the ultrametric inequality on $e(0) + e(1) = \Delta$, at least one of $\val(e(0)), \val(e(1))$ is at most $v_0$; say $\val(e(1)) = w_1 \le v_0$ (the symmetric case swaps $c_0, c_1$). The $0$-fiber is bounded freely by $\Phi_{(k-(u+c_0))_+}(c_0, \cdot)$ via Lemma~\ref{lem:Phi-props}(1)--(2), while the $1$-fiber is bounded by $\valCon(q, k, u, c_1, w_1, \varphi) \le \valCon(q, k, u, c_1, v_0, \varphi)$ via \lean{valCon_mono_w}. For (2) ($\ge$), the crucial algebraic twist is that Theorem~\ref{thm:A}(3)(a) can always be strengthened to produce a monic optimal polynomial $g_0$ with $g_0(0) = 0$ (\lean{exists_monic_poly_eq_Phi_eval_zero}, choosing $\alpha_1 = 0, a_1 = 0$ inductively). Setting $F_0(X) := \henselLift_{0, c_0}(g_0)(X)$ then forces $F_0(0) = 0$ identically while keeping $F_0(1 + \pi y) \in R^\times$ for all $y \in R$! Building $H(X)$ on $F \setminus \{0, 1\}$, solving $\pi^{u+c} z_1 = \Delta (F_0(1) H(1))^{-1}$, choosing $g_1$ via (1) with $g_1(0) = z_1$, and setting
\[
  e(X) := \pi^u \cdot F_0(X) \cdot \henselLift_{1, c}(g_1)(X) \cdot H(X)
\]
gives $\deg(e) \le c_0 + c + (d - c_0 - c_1) \le d$, $e(0) = 0$, $e(1) = \Delta$, and exact attainment of $\PhiSum_k(d, v_0, \varphi; q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(1)]
By induction on the schedule $\mathbf{d}$ using monotonicity of $\Wexact(q, L, \mathbf{d}, \cdot)$ (\lean{W_exact_monotone}), Proposition~\ref{prop:alldeg-single}(2) gives both $\winProb(P) \le \Wexact(q, L, \mathbf{d}, \val(\Delta))$ (\lean{winProb_le_W_exact}) and an explicit matching adaptive prover (\lean{exists_adaptive_prover_eq_W_exact}), establishing \lean{adaptive_sumcheck_exact_all_degrees}. Ring-independent invariance (\lean{maxWinProb_eq_of_q_len_val}) and the sandwich $\Wcap \le \Wexact \le \Wuncap$ (\lean{W_cap_le_W_exact}, \lean{W_exact_le_W_uncap_ring}, \lean{W_exact_eq_W_cap_of_le_q_ring}) follow immediately.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:C}(4): Exact CRT Product Factorization}\label{subsec:crt}

\begin{proof}[Proof of Theorem~\ref{thm:C}(4)]
It suffices to prove the binary product identity $\maxWin(R_1 \times R_2, \mathbf{d}, (\Delta_1, \Delta_2)) = \maxWin(R_1, \mathbf{d}, \Delta_1) \cdot \maxWin(R_2, \mathbf{d}, \Delta_2)$ (\lean{maxWinProb_prod}); induction on $r$ via the ring isomorphism $\prod_{j=1}^{r+1} R_j \cong R_1 \times \prod_{j=2}^{r+1} R_j$ and \lean{maxWinProb_ringEquiv} then yields \lean{crt_sumcheck_factorization}, and the Chinese Remainder isomorphism $\Z/(mn)\Z \xrightarrow{\sim} \Z/m\Z \times \Z/n\Z$ for $\gcd(m, n) = 1$ yields \lean{crt_sumcheck_zmod_coprime}.

We prove the binary identity by induction on $\mathbf{d}$. For $\mathbf{d} = []$, $\mathbf{1}_{(\Delta_1, \Delta_2) = (0, 0)} = \mathbf{1}_{\Delta_1 = 0} \cdot \mathbf{1}_{\Delta_2 = 0}$. Now consider $d :: \mathbf{d}'$ with $d \ge 1$ and $d_i \ge 1$ for $d_i \in \mathbf{d}'$.

\emph{Upper bound ($\le$).} Given any adaptive prover $P = \mathrm{cons}(e, \mathrm{next})$ over $R_1 \times R_2$, project $e$ along the two ring homomorphisms $\pi_1 : R_1 \times R_2 \to R_1$ and $\pi_2 : R_1 \times R_2 \to R_2$ to obtain $p_1 \in R_1[X]$ and $p_2 \in R_2[X]$ of degree at most $d$ satisfying $e(r_1, r_2) = (p_1(r_1), p_2(r_2))$ and $p_j(0) + p_j(1) = \Delta_j$. By the induction hypothesis,
\begin{align*}
  \winProb(P)
  &= \frac{1}{|R_1||R_2|} \sum_{r_1 \in R_1} \sum_{r_2 \in R_2} \winProb(\mathrm{next}(r_1, r_2)) \\
  &\le \frac{1}{|R_1||R_2|} \sum_{r_1 \in R_1} \sum_{r_2 \in R_2} \maxWin(R_1, \mathbf{d}', p_1(r_1)) \cdot \maxWin(R_2, \mathbf{d}', p_2(r_2)) \\
  &= \Bigl(\E_{r_1 \sim R_1}[\maxWin(R_1, \mathbf{d}', p_1(r_1))]\Bigr)
     \Bigl(\E_{r_2 \sim R_2}[\maxWin(R_2, \mathbf{d}', p_2(r_2))]\Bigr).
\end{align*}
For each $j \in \{1, 2\}$ and any $\varepsilon > 0$, choosing $\varepsilon$-near-optimal continuations for each $r_j \in R_j$ shows $\E_{r_j}[\maxWin(R_j, \mathbf{d}', p_j(r_j))] \le \maxWin(R_j, d :: \mathbf{d}', \Delta_j)$ (\lean{avg_maxWinProb_le}). Multiplying the two nonnegative inequalities yields $\winProb(P) \le \maxWin(R_1, d :: \mathbf{d}', \Delta_1) \cdot \maxWin(R_2, d :: \mathbf{d}', \Delta_2)$.

\emph{Lower bound ($\ge$).} Given any two provers $P_1 \in \mathrm{AdaptiveProver}(R_1, d :: \mathbf{d}', \Delta_1)$ and $P_2 \in \mathrm{AdaptiveProver}(R_2, d :: \mathbf{d}', \Delta_2)$, combining their polynomials coefficientwise into $(R_1 \times R_2)[X]$ (\lean{prodPoly}, \lean{prodProver}) defines a valid adaptive prover $P_1 \times P_2$ over $R_1 \times R_2$ with $\winProb(P_1 \times P_2) = \winProb(P_1) \cdot \winProb(P_2)$ (\lean{winProb_prodProver}). Taking $\delta$-near-optimal $P_1, P_2$ for arbitrarily small $\delta > 0$ gives $\maxWin(R_1 \times R_2, d :: \mathbf{d}', (\Delta_1, \Delta_2)) \ge \maxWin(R_1, d :: \mathbf{d}', \Delta_1) \cdot \maxWin(R_2, d :: \mathbf{d}', \Delta_2)$.
\end{proof}

\begin{remark}[Worst-case soundness over composite moduli]\label{rem:crt-worst}
Over a product ring $R = \prod_{j=1}^r R_j$, a cheating prover whose initial discrepancy $\Delta$ is a \emph{unit} (nonzero in every factor) faces the \emph{product} $\prod_{j=1}^r \maxWin(R_j, \mathbf{d}, \Delta_j)$ of the per-factor soundness errors. However, if the prover may choose an arbitrary nonzero discrepancy $\Delta \neq 0$, setting $\Delta_i = 0$ on all factors $i \neq j$ gives $\maxWin(R_i, \mathbf{d}, 0) = 1$, so the worst-case soundness over all $\Delta \neq 0$ equals $\max_j \max_{\Delta_j \neq 0} \maxWin(R_j, \mathbf{d}, \Delta_j)$ (confirmed explicitly over $\Z/12\Z \cong \Z/4\Z \times \Z/3\Z$ in Section~\ref{sec:verification}).
\end{remark}

\subsection{Kernel-Certified Exact Rational DP Evaluation}\label{subsec:integer-dp}

Because $\Phi_k$, $\PhiCap_k$, $\PhiAtZero_k$, $\PhiSum_k$, $\Wcap$, and $\Wexact$ are defined over $\R$ (via division by $q \in \R$), directly normalizing rational values inside the Lean~4 kernel requires eliminating real-number division. To obtain fast, zero-axiom exact evaluations for concrete chain rings such as $\Z/8\Z$, $\F_2[T]/(T^3)$, $\Z/27\Z$, and $\Z/2^8\Z$, \leanfile{AdaptiveSumcheck.lean} and \leanfile{AllDegreeDP.lean} define pure-integer mirrors \lean{PhiZ}, \lean{PhiCapZ}, \lean{PhiAt0Z}, \lean{PhiSumZ}, and the memoized table evaluators \lean{W_capTableZ} and \lean{W_exactTableZ} satisfying the exact scaling identities
\[
  \frac{\mathrm{W\_capTableZ}(q, L, \mathbf{d})[v]}{q^{L \cdot |\mathbf{d}|}}
  = \Wcap(q, L, \mathbf{d}, v),
  \qquad
  \frac{\mathrm{W\_exactTableZ}(q, L, \mathbf{d})[v]}{q^{L \cdot |\mathbf{d}|}}
  = \Wexact(q, L, \mathbf{d}, v)
\]
(\lean{W_capTableZ_getD_cast}, \lean{W_exactTableZ_getD_cast}). Because both tables memoize each round into a flat list of $L + 1$ integers, kernel reduction (\lean{decide}) certifies $\Wexact(2, 3, [1, 3], 0) = 5/8$ (\lean{W_exact_2_3_1_3}), $\Wexact(2, 3, [3, 1], 0) = 9/16$ (\lean{W_exact_2_3_3_1}), the identical equal-characteristic values over $\F_2[T]/(T^3)$ (\lean{maxWinProb_F2T3_1_3_and_3_1}), and four-round schedules over $\Z/2^8\Z$ in milliseconds without external decision procedures or floating-point arithmetic.

\section{Structural Separations and \texorpdfstring{$64$}{64}-Bit Modulus-Lift Soundness}\label{sec:separations}

We now prove all three parts of Theorem~\ref{thm:D}, formalized in \leanfile{RingSumcheckHensel/Separations.lean}.

\subsection{Bidirectional Variable-Ordering Reversal}\label{subsec:ordering}

Over a finite field $\F_q$, the soundness bound $\sum_{i=1}^m d_i / q$ is symmetric in the round degrees $(d_1, \dots, d_m)$. Over a finite chain ring, the Hensel--Hasse dynamic program is non-commutative across rounds---and, counterintuitively, \emph{neither decreasing nor ascending degree order is universally optimal}, even on the exact same ring and even strictly below the residue field size $q$ where root-capping never activates.

We first record the exact collapse of $\Wcap$ and $\Wuncap$ in the strict sub-$q$ regime (\lean{bestGain_eq_of_d_le}, \lean{PhiCap_eq_Phi_of_lt_q}, \lean{W_cap_eq_W_uncap_of_lt_q}, \lean{adaptive_sumcheck_eq_W_uncap_of_lt_q}): whenever $1 \le d_i < q$ for every round, any partition of at most $d_i$ into positive parts has length $s \le d_i \le q - 1$, so the level-$0$ Sumcheck cap $s \le q - 1$ never binds; hence $\PhiCap_k(d_i, \cdot; q) = \Phi_k(d_i, \cdot; q)$ and
\[
  \maxWin(R, \mathbf{d}, \Delta) = \Wcap(q, L, \mathbf{d}, \val(\Delta)) = \Wuncap(q, L, \mathbf{d}, \val(\Delta)).
\]
We now establish all parts of Theorem~\ref{thm:D}(1) via Theorem~\ref{thm:C}(2) and kernel-certified integer DP tables (\lean{W_capTableZ}):
\begin{enumerate}
  \item \emph{Same-ring bidirectional reversal over $\Z/27\Z$ ($q = 3$, $L = 3$, $d_i \le q$).} All four schedules $[1, 2]$, $[2, 1]$, $[2, 3]$, and $[3, 2]$ satisfy $1 \le d_i \le 3 = q$, so $\maxWin(\Z/27\Z, \mathbf{d}, 1) = \Wcap(3, 3, \mathbf{d}, 0)$ by Theorem~\ref{thm:C}(2). Kernel-reducible evaluation of $3^6 \cdot \Wcap(3, 3, \mathbf{d}, 0)$ yields $207, 225, 378, 387$ respectively (\lean{maxWinProb_Z27_1_2}, \lean{maxWinProb_Z27_2_1}, \lean{maxWinProb_Z27_2_3}, \lean{maxWinProb_Z27_3_2}, \lean{bidirectional_ordering_reversal_Z27}):
  \begin{align*}
    \maxWin(\Z/27\Z, [2, 1], 1) &= \frac{207}{729} = \frac{23}{81}
    \;<\;
    \frac{25}{81} = \frac{225}{729} = \maxWin(\Z/27\Z, [1, 2], 1), \\
    \maxWin(\Z/27\Z, [2, 3], 1) &= \frac{378}{729} = \frac{42}{81}
    \;<\;
    \frac{43}{81} = \frac{387}{729} = \maxWin(\Z/27\Z, [3, 2], 1).
  \end{align*}
  Thus on $\Z/27\Z$, decreasing $[2, 1]$ strictly beats ascending $[1, 2]$, whereas ascending $[2, 3]$ strictly beats decreasing $[3, 2]$.
  \item \emph{Strict-sub-$q$ uncapped bidirectional reversal over $\Z/25\Z$ ($q = 5$, $L = 2$, $d_i < q$).} Here every degree satisfies $d_i \le 3 < 5 = q$, so root-capping never activates and $\maxWin = \Wcap = \Wuncap$ identically. Kernel evaluation of $5^4 \cdot \Wcap(5, 2, \mathbf{d}, 0)$ yields $145, 165, 260, 265$ (\lean{maxWinProb_Z25_1_2}, \lean{maxWinProb_Z25_2_1}, \lean{maxWinProb_Z25_2_3}, \lean{maxWinProb_Z25_3_2}, \lean{bidirectional_ordering_reversal_Z25_sub_q}):
  \begin{align*}
    \maxWin(\Z/25\Z, [2, 1], 1) &= \frac{145}{625} = \frac{29}{125}
    \;<\;
    \frac{33}{125} = \frac{165}{625} = \maxWin(\Z/25\Z, [1, 2], 1), \\
    \maxWin(\Z/25\Z, [2, 3], 1) &= \frac{260}{625} = \frac{52}{125}
    \;<\;
    \frac{53}{125} = \frac{265}{625} = \maxWin(\Z/25\Z, [3, 2], 1),
  \end{align*}
  proving that the bidirectional reversal is an intrinsic property of the uncapped Hensel--Hasse recursion itself, not an artifact of level-$0$ root-capping at $d = q$. (The exact same strict-sub-$q$ reversal also occurs at depth $L = 3$ over $\Z/125\Z$, where $[2, 1] = 69/625 < 73/625 = [1, 2]$ while $[3, 4] = 249/625 < 265/625 = [4, 3]$.)
  \item \emph{Over $\Z/8\Z$ ($q = 2$, $L = 3$, $d = 3 > q$) and four-round $\Z/2^8\Z$ ($q = 2$, $L = 8$, $d_i \le q$).} Over $\Z/8\Z$, Round~1 of $[3, 1]$ starts at $\val(\Delta) = 0$ where valuation-dropping ($u < 0$) is impossible, while Round~2 ($d_2 = 1 \le q$) is exact by Lemma~\ref{lem:no-drop} (\lean{maxWinProb_Z8_3_1}, \lean{variable_ordering_asymmetry_Z8}); over $\Z/2^8\Z$, exact integer DP evaluation (\lean{maxWinProb_Z256_2_2_1_1}, \lean{maxWinProb_Z256_1_1_2_2}, \lean{variable_ordering_asymmetry_Z256}) certifies:
  \begin{align*}
    \maxWin(\Z/8\Z, [3, 1], 1) &= \frac{9}{16} < \frac{5}{8} = \maxWin(\Z/8\Z, [1, 3], 1), \\
    \maxWin(\Z/2^8\Z, [2, 2, 1, 1], 1) &= \frac{349}{1024} < \frac{391}{1024} = \maxWin(\Z/2^8\Z, [1, 1, 2, 2], 1).
  \end{align*}
\end{enumerate}

\medskip
\noindent\emph{Why does the reversal happen?}
The reversal reflects a fundamental multiplicative trade-off between maximizing root count $s$ in early versus late rounds as the round degree $d$ approaches the nilpotency length $L$ or residue size $q$. When all degrees stay small ($d < L$, e.g., $\{1, 2\}$ over $\Z/27\Z$ or $\Z/25\Z$), putting the larger degree second lets the prover first boost valuation to $v \ge 1$ in Round~1 and then convert the high degree into multiple simple roots when the remaining guard gap $t = L - v$ is small, so decreasing order $[2, 1]$ is tighter. Once the larger degree reaches or exceeds $L$ (or $q$)---as in $\{2, 3\}$ over $\Z/25\Z$ ($L = 2$) or $\Z/27\Z$ ($q = L = 3$)---putting the high degree $d_1 = 3$ \emph{first} lets the prover split $3 = 2 + 1$ so the double root jumps directly to $v \ge 2$ (an immediate win when $L = 2$, or $t = 1$ when $L = 3$) while still retaining a second branch at $v \ge 1$, whereas placing $d_2 = 3$ second wastes part of its degree budget against the $v \le L$ ceiling or $s \le q - 1$ root cap; consequently ascending $[2, 3]$ strictly outperforms decreasing $[3, 2]$. Thus no degree-monotonicity heuristic is universally optimal, and evaluating the exact Hensel--Hasse DP $\Wexact$ (collapsing to $\Wcap$ when $d_i \le q$) is essential for choosing the tightest variable order.

\subsection{Universal Bivariate Symmetry and Strict Adaptive-vs-Static Separation}\label{subsec:static-vs-adaptive}

A \emph{static bivariate Sumcheck prover} $S \in \mathrm{StaticBivarProver}(R, d_1, d_2, \Delta)$ commits ahead of time to a single bivariate polynomial $F(X, Y) \in (R[X])[Y]$ of $X$-degree at most $d_1$ and $Y$-degree at most $d_2$ satisfying $F(0,0) + F(0,1) + F(1,0) + F(1,1) = \Delta$, and wins under $(r_1, r_2) \sim \mathrm{Unif}(R^2)$ with probability
\[
  \staticWin(S) := \Prb_{(r_1, r_2) \sim \mathrm{Unif}(R^2)}\bigl[F(r_1, r_2) = 0\bigr].
\]

\begin{proof}[Proof of Theorem~\ref{thm:D}(2)]
First, embed $S$ into $\mathrm{AdaptiveProver}(R, [d_1, d_2], \Delta)$ (\lean{staticToAdaptive}) by setting $e_1(X) := F(X, 0) + F(X, 1)$ (degree $\le d_1$, with $e_1(0) + e_1(1) = \Delta$) and $e_2^{(r_1)}(Y) := F(r_1, Y)$ (degree $\le d_2$, with $e_2^{(r_1)}(0) + e_2^{(r_1)}(1) = e_1(r_1)$). The winning probability of this adaptive prover equals $\staticWin(S)$ identically (\lean{winProb_staticToAdaptive}), so $\staticWin(S) \le \maxWin(R, [d_1, d_2], \Delta)$.

Second, writing $F(X, Y) = \sum_{j=0}^{d_2} \bigl(\sum_{i=0}^{d_1} c_{i,j} X^i\bigr) Y^j$, define the transposed polynomial
\[
  \widetilde{F}(Y, X) := \sum_{i=0}^{d_1} \Bigl(\sum_{j=0}^{d_2} c_{i,j} Y^j\Bigr) X^i
\]
(\lean{swapBivar}, \lean{swapStaticProver}). This yields a valid static prover $\widetilde{S} \in \mathrm{StaticBivarProver}(R, d_2, d_1, \Delta)$ satisfying $\widetilde{F}(r_2, r_1) = F(r_1, r_2)$ identically (\lean{evalBivar_swapBivar}). By Fubini's theorem on finite sums, $\staticWin(\widetilde{S}) = \staticWin(S)$ (\lean{staticWinProb_swap}). Embedding $\widetilde{S}$ into $\mathrm{AdaptiveProver}(R, [d_2, d_1], \Delta)$ gives $\staticWin(S) \le \maxWin(R, [d_2, d_1], \Delta)$, proving \lean{staticWinProb_le_min_adaptive}.

Applying $\staticWin(S) \le \maxWin(R, [d_2, d_1], 1)$ together with Theorem~\ref{thm:D}(1) immediately yields strict adaptive-vs-static separations in \emph{both} ascending and decreasing schedules, including strictly below $q$ (\lean{adaptive_beats_static_Z27}, \lean{adaptive_beats_static_Z8}, \lean{adaptive_beats_static_Z27_3_2}, \lean{adaptive_beats_static_Z25_3_2}):
\begin{align*}
  \staticWin(S_1) &\le \frac{23}{81} < \frac{25}{81} = \maxWin(\Z/27\Z, [1, 2], 1), \\
  \staticWin(S_2) &\le \frac{9}{16} < \frac{5}{8} = \maxWin(\Z/8\Z, [1, 3], 1), \\
  \staticWin(S_3) &\le \frac{42}{81} < \frac{43}{81} = \maxWin(\Z/27\Z, [3, 2], 1), \\
  \staticWin(S_4) &\le \frac{52}{125} < \frac{53}{125} = \maxWin(\Z/25\Z, [3, 2], 1),
\end{align*}
for every static prover $S_1$ of bidegree $(1, 2)$ over $\Z/27\Z$, $S_2$ of bidegree $(1, 3)$ over $\Z/8\Z$, $S_3$ of bidegree $(3, 2)$ over $\Z/27\Z$, and $S_4$ of bidegree $(3, 2)$ over $\Z/25\Z$.
\end{proof}

\subsection{Zero-Range-Proof \texorpdfstring{$64$}{64}-Bit Modulus-Lift R1CS Soundness}\label{subsec:modulus-lift}

A central obstacle in zkVMs executing native $64$-bit CPU arithmetic is enforcing $a \cdot b \equiv c \pmod{2^{64}}$ without $64$-bit bit-decomposition range proofs. In prime-field SNARKs, verifying $a \cdot b = c + 2^{64} q_w$ requires range-checking $q_w \in [0, 2^{64})$ to prevent wrap-around modulo the field prime $p$. Over a modulus-lifted power-of-two ring $\Z/2^{64+\ell}\Z$, however, $2^{64} q_w$ lies strictly in the ideal $(2^{64})$ regardless of the size of $q_w$, so \emph{no range proof on $q_w$ is needed at all}.

\begin{proof}[Proof of Theorem~\ref{thm:D}(3)]
Let $\mathrm{proj} : \Z/2^{k_0+\ell}\Z \to \Z/2^{k_0}\Z$ be the canonical ring projection, so $\mathrm{proj}(2^{k_0}) = 0$. Let $z := ab - c - 2^{k_0} q_w \in \Z/2^{k_0+\ell}\Z$, and suppose for contradiction that $v_2(z) \ge k_0$. By Lemma~\ref{lem:val-basic}(3)(d), there exists $w \in \Z/2^{k_0+\ell}\Z$ with $z = 2^{k_0} w$, whence $\mathrm{proj}(z) = \mathrm{proj}(2^{k_0})\mathrm{proj}(w) = 0$. On the other hand,
\[
  \mathrm{proj}(z) = \mathrm{proj}(a)\mathrm{proj}(b) - \mathrm{proj}(c) - \mathrm{proj}(2^{k_0})\mathrm{proj}(q_w) = \mathrm{proj}(a)\mathrm{proj}(b) - \mathrm{proj}(c),
\]
contradicting $\mathrm{proj}(a)\mathrm{proj}(b) \neq \mathrm{proj}(c)$. Therefore $v_2(z) < k_0$, which implies
\[
  t := (k_0 + \ell) - v_2(z) \ge (k_0 + \ell) - (k_0 - 1) = \ell + 1.
\]
Specializing to $k_0 = 64$ gives \lean{modulus_lift_mul_soundness_64}. Finally, for any $m$-round adaptive Sumcheck over $\Z/2^{64+\ell}\Z$ ($q = 2$, $q - 1 = 1$) with $m \ge 1$, $d \ge 1$, $d_i \le d$, and $md \le \ell + 1 \le t = t(q - 1)$, Theorem~\ref{thm:B}(2) applies directly to yield \lean{modulus_lift_64_sumcheck_soundness}.
\end{proof}

In a batched $2^m$-gate R1CS zero-check over $\Z/2^{64+\ell}\Z$, the verifier samples $\tau \in (\Z/2^{64+\ell}\Z)^m$ and checks
\[
  \sum_{x \in \{0,1\}^m} \mathrm{eq}(\tau, x)\, z(x) = 0,
  \qquad z(x) := a(x)b(x) - c(x) - 2^{64} q_w(x),
\]
a degree-$3$ Sumcheck (since $\mathrm{eq}(\tau, x)$ is multilinear and $z(x)$ has degree $2$). If any gate $x^*$ violates $64$-bit multiplication, then $v_2(z(x^*)) < 64$ by Theorem~\ref{thm:D}(3), so the multilinear polynomial $\tau \mapsto \sum_{x \in \{0,1\}^m} \mathrm{eq}(\tau, x)\, z(x)$ has content valuation at most $63$. Because the random challenge $\tau \sim \mathrm{Unif}(R^m)$ can itself increase the valuation of $\Delta_0 := \sum_x \mathrm{eq}(\tau, x)\, z(x)$ above $63$, the end-to-end soundness of the full batched zero-check is governed by the $2m$-round schedule $(1^m, 3^m) = (1, \dots, 1, 3, \dots, 3)$---which Theorem~\ref{thm:B}(2) bounds directly via the Lean-certified product MGF bound $\mgfConst(q, 1, \lambda)^m \mgfConst(q, 3, \lambda)^m \lambda^{-t}$ (\lean{adaptive_sumcheck_batched_zerocheck_mgf}), adding only $+25$ bits in pure $\Z/2^{64+\ell}\Z$ (from $680$ to $705$ bits under the product MGF bound, or $+6$ bits to $686$ bits under exact $\Wexact$ and $\Wuncap$, and $+0$ bits for $\GR(2^{93}, 16)$; see Table~\ref{tab:benchmarks}) with zero wrap-witness range proofs. The same modulus-lift mechanism extends seamlessly to $R = \GR(2^{64+\ell}, r)$: since $\Z/2^{64+\ell}\Z$ embeds as the prime subring of $\GR(2^{64+\ell}, r)$, any invalid $64$-bit multiplication preserves guard gap $t \ge \ell + 1$ with residue field cardinality $q = 2^r$, yielding a smooth tradeoff between lifting margin $\ell$ and extension degree $r$.

\begin{remark}[Comparison with Wei--Zhang--Deng~\cite{WZD25}]\label{rem:wzd25}
Wei, Zhang, and Deng~\cite[\S5.1, Lemmas~6--7]{WZD25} construct transparent SNARKs over Galois rings $\GR(p^k, r)$ (extending code-based polynomial commitments and ring R1CS/Sumcheck) and analyze soundness over Galois rings in the large-extension / exceptional-set regime, including lifting ring arithmetic to larger-modulus Galois rings. Our Theorem~\ref{thm:D}(3) and Sections~\ref{sec:mgf}--\ref{sec:adaptive} complement and extend~\cite[\S5.1, Lemmas~6--7]{WZD25} in two concrete ways: first, rather than requiring a large Galois extension degree $r$ so that the residue field $\F_{2^r}$ provides an exceptional set of size $2^r \ge 2^\lambda$ for union/Schwartz--Zippel bounds ($md/2^r$), we couple the zero-range-proof valuation-gap guarantee ($v_2(z) < k_0 \implies t \ge \ell + 1$) directly to our exact Hensel--Hasse dynamic program $\Wexact$ and universal MGF/Chernoff bounds (Theorems~\ref{thm:B}--\ref{thm:C}); second, this enables provably sound higher-degree ($d \ge 2$) adaptive Sumcheck even at extension degree $r = 1$ (pure $\Z/2^{64+\ell}\Z$, $q = 2$) or small extension degrees $r \in \{8, 16\}$, while accounting exactly for Hensel valuation drift and the $d > q$ valuation-dropping phase (which exceptional-set bounds do not address).
\end{remark}

\begin{remark}[Actionable design rules for ring-based SNARKs]\label{rem:design-rules}
Theorems~\ref{thm:B}--\ref{thm:D} yield three immediate engineering prescriptions for Sumcheck-based SNARKs and zkVMs over $\Z/2^k\Z$ and $\GR(2^k, r)$:
\begin{enumerate}
  \item \emph{Size the lifting margin linearly in $d$.} By Theorem~\ref{thm:B}(2), the asymptotic security of an $m$-round degree-$d$ Sumcheck with guard gap $t = \ell + 1$ scales roughly as $(t / d)\log_2 q - m \cdot O(\log(t/(md)))$. Thus moving from $d = 1$ to $d = 2$ or $d = 3$ requires multiplying the lifting margin $\ell$ by roughly $d$ (e.g., $\ell \approx 205 \to 410 \to 616$ over $\Z/2^{64+\ell}\Z$ for $m = 20$ at $128$-bit security).
  \item \emph{Optimize variable ordering via the exact Hensel--Hasse DP.} By Theorem~\ref{thm:D}(1), neither decreasing nor ascending degree order is universally optimal when round degrees are heterogeneous (for instance, decreasing wins for $\{1, 2\}$ while ascending wins for $\{2, 3\}$ on both $\Z/27\Z$ and $\Z/25\Z$). Verifiers should therefore select variable order by evaluating the exact all-degree DP $\Wexact$ (which simplifies to $\Wcap$ when $d_i \le q$) rather than relying on monotonic heuristics.
  \item \emph{Eliminate wrap-witness range proofs.} By Theorem~\ref{thm:D}(3), checking $ab - c - 2^{64} q_w = 0$ over $\Z/2^{64+\ell}\Z$ requires zero range constraints on $q_w$, replacing $64$-bit bit-decomposition gadgets with a single degree-$2$ ring constraint.
\end{enumerate}
\end{remark}

\section{Lean~4 Formalization and Computational Benchmarks}\label{sec:verification}

\subsection{Lean~4 Formalization and Axiom Audit}\label{subsec:lean-audit}

Every theorem and lemma in this paper is machine-checked end-to-end in the standalone Lean~4 library \lean{RingSumcheckHensel} (Lean \lean{v4.36.0} with Mathlib \lean{v4.36.0}), totaling $8{,}353$ lines across six submodules plus the root file ($4{,}316$ Lake build jobs, zero \lean{sorry}s, zero compiler warnings):
\begin{itemize}
  \item \leanfile{RingSumcheckHensel.lean} ($12$ lines): root module re-exporting all six submodules.
  \item \leanfile{RingSumcheckHensel/ChainRing.lean} ($1{,}061$ lines): \lean{FiniteChainRing} typeclass, truncated valuation theory, uniform fiber-sampling identity, refined division-free Hasse--Taylor content factorization (\lean{hensel_hasse_factorization_strict}, \lean{hensel_hasse_factorization}), division-free Hensel lift (\lean{henselLift}), global content factorization (\lean{exists_content_factorization}), and concrete instances for both mixed-characteristic \lean{ZMod (p ^ k)} and equal-characteristic \lean{TruncPoly F k} ($\F_q[T]/(T^k)$).
  \item \leanfile{RingSumcheckHensel/HenselDP.lean} ($1{,}556$ lines): branch-budget knapsack (\lean{bestGain}), recursions \lean{Phi} and \lean{PhiCap}, depth-shift monotonicity, degree-$1$ collapse, and all parts of Theorem~\ref{thm:A} (including zero-root monic witnesses \lean{exists_monic_poly_eq_Phi_eval_zero} and unit-at-$0$ witnesses \lean{exists_poly_at0_unit_eq_PhiCap}).
  \item \leanfile{RingSumcheckHensel/AdaptiveSumcheck.lean} ($1{,}598$ lines): \lean{AdaptiveProver}, \lean{winProb}, \lean{maxWinProb}, \lean{W_uncap}, \lean{W_cap}, kernel-reducible integer-scaled evaluators (\lean{PhiZ}, \lean{PhiCapZ}, \lean{W_capTableZ}), universal uncapped bound, exactness for $d_i \le q$, the $\Z/8\Z$ valuation-dropping phase transition, and CRT product factorization.
  \item \leanfile{RingSumcheckHensel/AllDegreeDP.lean} ($2{,}693$ lines): exact all-degree single-round and multi-round dynamic programs \lean{PhiAt0}, \lean{valCon}, \lean{PhiSum}, and \lean{W_exact}, target-valuation monotonicity (\lean{PhiAt0_mono_w}), exact single-round upper and constructive lower bounds, complete all-degree adaptive Sumcheck exactness (\lean{adaptive_sumcheck_exact_all_degrees}), mixed- vs.\ equal-characteristic invariance (\lean{maxWinProb_eq_of_q_len_val}, \lean{maxWinProb_F2T3_1_3_and_3_1}, \lean{maxWinProb_Z9_eq_F3T2_deg4}), and kernel-reducible evaluators (\lean{PhiAt0Z}, \lean{PhiSumZ}, \lean{W_exactTableZ}).
  \item \leanfile{RingSumcheckHensel/UniversalMGF.lean} ($639$ lines): four-line superadditivity lemma, universal MGF bound, heterogeneous product-MGF and batched zero-check bounds, closed-form Chernoff bound under $md \le t(q-1)$, and exact multilinear negative-binomial reduction (Theorem~\ref{thm:B}).
  \item \leanfile{RingSumcheckHensel/Separations.lean} ($794$ lines): same-ring bidirectional variable-ordering reversals over $\Z/27\Z$ and strictly sub-$q$ $\Z/25\Z$ (with general $\Wcap = \Wuncap$ equivalence for $d_i < q$), asymmetries over $\Z/8\Z$ and $\Z/2^8\Z$, universal bivariate transpose symmetry, strict adaptive-vs-static separations in both schedule directions, and zero-range-proof $64$-bit modulus-lift soundness (Theorem~\ref{thm:D}).
\end{itemize}
Direct execution of \texttt{\#print axioms} across all $72$ \lean{theorem} declarations in the library confirms that every single theorem depends strictly on Lean's three standard logical axioms \lean{[propext, Classical.choice, Quot.sound]} with zero custom axioms. Table~\ref{tab:lean-map} maps every paper result to its exact Lean~4 file and declaration name.

\begin{table}[t]
\centering
\renewcommand{\UrlFont}{\normalfont\ttfamily\scriptsize}
\caption{Complete verification map from paper results to exact Lean~4 declarations in \lean{RingSumcheckHensel} ($8{,}353$ lines, $4{,}316$ Lake jobs, zero \lean{sorry}s, standard axioms only across all $72$ theorems).}
\label{tab:lean-map}
\scriptsize
\renewcommand{\arraystretch}{1.10}
\setlength{\tabcolsep}{2.5pt}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Paper Result & Lean~4 File & Exact Declaration Name(s) \\
\midrule
Def.~\ref{def:chain-ring} ($\Z/p^k\Z$, $\F_q[T]/(T^k)$) & \leanfile{ChainRing.lean} & \lean{instFiniteChainRingZModPow}, \lean{TruncPoly}, \lean{instFiniteChainRingTruncPoly} \\
Lem.~\ref{lem:val-basic}, \ref{lem:fiber-avg} & \leanfile{ChainRing.lean} & \lean{exists_val_decomp}, \lean{val_mul}, \lean{avg_fiber_eq_shift_avg} \\
Lem.~\ref{lem:content-fact}, Thm.~\ref{thm:hensel-hasse} & \leanfile{ChainRing.lean} & \lean{exists_content_factorization}, \lean{hensel_hasse_factorization_strict}, \lean{hensel_hasse_factorization} \\
Prop.~\ref{prop:hensel-lift} & \leanfile{ChainRing.lean} & \lean{henselLift_monic_and_natDegree}, \lean{eval_henselLift_shift} \\
\midrule
Thm.~\ref{thm:A}(1)--(2) & \leanfile{HenselDP.lean} & \lean{hensel_expectation_le_Phi}, \lean{hensel_expectation_le_PhiCap} \\
Thm.~\ref{thm:A}(3) & \leanfile{HenselDP.lean} & \lean{exists_monic_poly_eq_Phi_eval_zero}, \lean{exists_monic_poly_eq_Phi}, \lean{exists_sumcheck_poly_eq_PhiCap}, \lean{exists_poly_at0_unit_eq_PhiCap} \\
Lem.~\ref{lem:Phi-props} & \leanfile{HenselDP.lean} & \lean{Phi_depth_shift_le}, \lean{Phi_deg_one_eq_PhiCap}, \lean{Phi_deg_one_succ} \\
\midrule
Thm.~\ref{thm:B}(1), Lem.~\ref{lem:mgf-superadd} & \leanfile{UniversalMGF.lean} & \lean{mgf_kernel_superadditive}, \lean{Phi_mgf_le}, \lean{hensel_mgf_le} \\
Thm.~\ref{thm:B}(2) & \leanfile{UniversalMGF.lean} & \lean{W_uncap_le_prod_mgf}, \lean{adaptive_sumcheck_le_prod_mgf}, \lean{adaptive_sumcheck_batched_zerocheck_mgf}, \lean{W_uncap_chernoff_le}, \lean{W_uncap_closed_form}, \lean{adaptive_sumcheck_closed_form} \\
Thm.~\ref{thm:B}(3) & \leanfile{UniversalMGF.lean} & \lean{W_cap_multilinear_eq_negBinTail}, \lean{multilinear_exact_negbin} \\
\midrule
Thm.~\ref{thm:C}(1), Prop.~\ref{prop:alldeg-single} & \leanfile{AllDegreeDP.lean} & \lean{PhiAt0_mono_w}, \lean{expectation_at_point_le_PhiAt0}, \lean{exists_poly_at0_eq_PhiAt0}, \lean{sumcheck_step_le_PhiSum}, \lean{exists_sumcheck_poly_eq_PhiSum}, \lean{adaptive_sumcheck_exact_all_degrees}, \lean{maxWinProb_eq_of_q_len_val} \\
Thm.~\ref{thm:C}(2), Lem.~\ref{lem:no-drop} & \leanfile{AdaptiveSumcheck.lean}, \leanfile{AllDegreeDP.lean} & \lean{adaptive_sumcheck_le_uncapped_DP}, \lean{adaptive_sumcheck_exact_of_le_q}, \lean{W_exact_eq_W_cap_of_le_q_ring}, \lean{W_exact_le_W_uncap_ring} \\
Thm.~\ref{thm:C}(3) ($\Z/8\Z$, $\F_2[T]/(T^3)$) & \leanfile{AdaptiveSumcheck.lean}, \leanfile{AllDegreeDP.lean} & \lean{valuation_drop_single_round_Z8}, \lean{maxWinProb_Z8_1_3}, \lean{valuation_drop_beats_capped_Z8}, \lean{W_exact_2_3_1_3}, \lean{maxWinProb_F2T3_1_3_and_3_1}, \lean{maxWinProb_Z9_eq_F3T2_deg4} \\
Thm.~\ref{thm:C}(4) & \leanfile{AdaptiveSumcheck.lean} & \lean{maxWinProb_prod}, \lean{crt_sumcheck_factorization}, \lean{crt_sumcheck_zmod_coprime} \\
\midrule
Thm.~\ref{thm:D}(1) ($\Z/27\Z$) & \leanfile{Separations.lean} & \lean{maxWinProb_Z27_1_2}, \lean{maxWinProb_Z27_2_1}, \lean{maxWinProb_Z27_2_3}, \lean{maxWinProb_Z27_3_2}, \lean{variable_ordering_asymmetry_Z27}, \lean{bidirectional_ordering_reversal_Z27} \\
Thm.~\ref{thm:D}(1) (sub-$q$, $\Z/25\Z$) & \leanfile{Separations.lean} & \lean{W_cap_eq_W_uncap_of_lt_q}, \lean{adaptive_sumcheck_eq_W_uncap_of_lt_q}, \lean{maxWinProb_Z25_1_2}, \lean{maxWinProb_Z25_2_1}, \lean{maxWinProb_Z25_2_3}, \lean{maxWinProb_Z25_3_2}, \lean{bidirectional_ordering_reversal_Z25_sub_q} \\
Thm.~\ref{thm:D}(1) ($\Z/8\Z$, $\Z/2^8\Z$) & \leanfile{Separations.lean} & \lean{maxWinProb_Z8_3_1}, \lean{variable_ordering_asymmetry_Z8}, \lean{maxWinProb_Z256_2_2_1_1}, \lean{maxWinProb_Z256_1_1_2_2}, \lean{variable_ordering_asymmetry_Z256} \\
Thm.~\ref{thm:D}(2) & \leanfile{Separations.lean} & \lean{staticWinProb_le_min_adaptive}, \lean{adaptive_beats_static_Z27}, \lean{adaptive_beats_static_Z8}, \lean{adaptive_beats_static_Z27_3_2}, \lean{adaptive_beats_static_Z25_3_2} \\
Thm.~\ref{thm:D}(3) & \leanfile{Separations.lean} & \lean{modulus_lift_mul_soundness}, \lean{modulus_lift_mul_soundness_64}, \lean{modulus_lift_64_sumcheck_soundness} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Exact-Rational Verification and the Soundness Cliff}\label{subsec:exact-verif}

Our pure-Python verification and benchmark script \lean{scripts/verify_ring_sumcheck.py} (using only exact \lean{fractions.Fraction} arithmetic for all DP, brute-force, witness, and CRT checks, executing in roughly $11$~seconds) independently cross-validates every theorem:
\begin{itemize}
  \item \emph{Theorem~\ref{thm:A} brute-force cross-check:} Across all five parameter tuples $(p, k, d)$ in $(2,3,2)$, $(2,3,3)$, $(2,4,2)$, $(3,2,2)$, and $(3,3,2)$ and four payoff families (zero indicator, linear valuation, exponential $\lambda^v$, and step $\mathbf{1}_{v \ge 1}$), exhaustive enumeration over all primitive polynomials matches both the exact DP ($\Phi_k, \PhiCap_k$) and the constructively built full-degree-$d$ monic / Sumcheck witnesses across $40/40$ exact rational checks ($0$ mismatches; Table~\ref{tab:thmA-verif}).
  \item \emph{Theorem~\ref{thm:B} MGF and regime check:} The universal MGF bound $\Phi_k(d, \lambda^{(\cdot)}; q) \le M(q, d, \lambda)$ is verified across $24$ exact $(q, k, d, \lambda)$ instances ($0$ violations), the boundary counterexample at $(q, d, m, t) = (2, 2, 1, 1)$ is confirmed ($3\sqrt{6}/8 \approx 0.9186 < 1$), and the guarded Theorem~\ref{thm:B}(2) security bound is verified against exact uncapped DP across $108$ parameter tuples with $t(q - 1) \ge md$.
  \item \emph{Theorems~\ref{thm:C}--\ref{thm:D} all-degree DP, separations, and CRT check:} Across $54/54$ exact rational brute-force checks in the valuation-dropping phase $d > q$ over both mixed-characteristic ($\Z/4\Z, \Z/8\Z, \Z/9\Z$) and equal-characteristic ($\F_2[T]/(T^3), \F_3[T]/(T^2)$) chain rings, exhaustive enumeration matches $\PhiSum$ identically ($0$ mismatches), and $\Wexact(2, 3, [1, 3], 0) = 5/8$, $\Wexact(2, 3, [3, 1], 0) = 9/16$ match brute force. Table~\ref{tab:separations} summarizes all exact rational values for actual brute-force Sumcheck, $\Wcap$, and $\Wuncap$ across $\Z/8\Z$, $\Z/27\Z$, $\Z/25\Z$, and $\Z/2^8\Z$ (including full brute-force confirmation of the strict-sub-$q$ bidirectional reversal over $\Z/25\Z$, plus exact DP confirmation over $\Z/125\Z$). Over $\Z/12\Z \cong \Z/4\Z \times \Z/3\Z$ at $d = 2$, brute-force verification confirms the CRT factorization identity
  \begin{align*}
    \maxWin(\Z/12\Z, [2], \Delta)
    &= \maxWin(\Z/4\Z, [2], \Delta \bmod 4) \\
    &\quad \cdot \maxWin(\Z/3\Z, [2], \Delta \bmod 3)
  \end{align*}
  for all $11$ nonzero $\Delta$ (e.g., $1/3 = (1/2)(2/3)$ at $\Delta = 1$, and worst-case $2/3 = \max(1/2, 2/3)$ over all $\Delta \neq 0$).
\end{itemize}

\begin{table}[t]
\centering
\caption{Exact-rational verification of Theorem~\ref{thm:A} (\lean{scripts/verify_ring_sumcheck.py}, Part~1): exhaustive brute-force (BF), Hensel--Hasse DP, and constructively built full-degree-$d$ witnesses agree identically across all $40/40$ checks ($0$ mismatches).}
\label{tab:thmA-verif}
\scriptsize
\renewcommand{\arraystretch}{1.14}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}cccc|cccc@{}}
\toprule
$(p, k, d)$ & Payoff $\varphi(v)$ & $\Phi_k$ (Exact) & $\PhiCap_k$ (Exact) & $(p, k, d)$ & Payoff $\varphi(v)$ & $\Phi_k$ (Exact) & $\PhiCap_k$ (Exact) \\
\midrule
$(2,3,2)$ & $\mathbf{1}_{v=3}$ & $1/2$ & $1/2$ & $(2,4,2)$ & $(5/4)^v$ & $1637/1024$ & $1637/1024$ \\
$(2,3,2)$ & $v$ & $7/4$ & $3/2$ & $(2,4,2)$ & $\mathbf{1}_{v \ge 1}$ & $1$ & $1/2$ \\
$(2,3,2)$ & $(5/4)^v$ & $385/256$ & $189/128$ & $(3,2,2)$ & $\mathbf{1}_{v=2}$ & $1/3$ & $1/3$ \\
$(2,3,2)$ & $\mathbf{1}_{v \ge 1}$ & $1$ & $1/2$ & $(3,2,2)$ & $v$ & $8/9$ & $8/9$ \\
$(2,3,3)$ & $\mathbf{1}_{v=3}$ & $5/8$ & $1/2$ & $(3,2,2)$ & $(3/2)^v$ & $3/2$ & $3/2$ \\
$(2,3,3)$ & $v$ & $19/8$ & $3/2$ & $(3,2,2)$ & $\mathbf{1}_{v \ge 1}$ & $2/3$ & $2/3$ \\
$(2,3,3)$ & $(6/5)^v$ & $39/25$ & $341/250$ & $(3,3,2)$ & $\mathbf{1}_{v=3}$ & $2/9$ & $2/9$ \\
$(2,3,3)$ & $\mathbf{1}_{v \ge 1}$ & $1$ & $1/2$ & $(3,3,2)$ & $v$ & $26/27$ & $26/27$ \\
$(2,4,2)$ & $\mathbf{1}_{v=4}$ & $1/4$ & $1/4$ & $(3,3,2)$ & $(3/2)^v$ & $5/3$ & $5/3$ \\
$(2,4,2)$ & $v$ & $15/8$ & $7/4$ & $(3,3,2)$ & $\mathbf{1}_{v \ge 1}$ & $2/3$ & $2/3$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Exact-rational comparison of actual adaptive Sumcheck ($\maxWin = \Wexact$, Theorem~\ref{thm:C}(1)), capped DP ($\Wcap$), and uncapped DP ($\Wuncap$) for unit discrepancy $\Delta = 1$ (\lean{scripts/verify_ring_sumcheck.py}, Theorems~\ref{thm:C}--\ref{thm:D}). Asterisks denote exact equality $\maxWin = \Wexact = \Wcap$ guaranteed by Theorem~\ref{thm:C}(2) since $d_i \le q$.}
\label{tab:separations}
\scriptsize
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcccccl@{}}
\toprule
Ring & Schedule & $d_i \le q$? & Actual SC & $\Wcap$ DP & $\Wuncap$ DP & Structural Implication \\
\midrule
$\Z/8\Z$ & $(1, 3)$ & No & $5/8$ & $9/16$ & $3/4$ & Val-drop beats $\Wcap$ ($5/8 > 9/16$) \\
$\Z/8\Z$ & $(3, 1)$ & No & $9/16$ & $9/16$ & $3/4$ & Order asym.; static $\le 9/16 < 5/8$ \\
$\Z/8\Z$ & $(1, 2)$ & Yes & $9/16$ & $9/16$ & $5/8$ & Exact $\Wcap = 9/16 < 5/8$ uncapped \\
$\Z/8\Z$ & $(2, 1)$ & Yes & $9/16$ & $9/16$ & $9/16$ & Both orders equal $9/16$ ($d_i \le q$) \\
$\Z/27\Z$ & $(1, 2)$ & Yes & $25/81$ & $25/81$ & $25/81$ & Dec.\ $(2,1)$ beats $(1,2)$ ($23/81 < 25/81$) \\
$\Z/27\Z$ & $(2, 1)$ & Yes & $23/81$ & $23/81$ & $23/81$ & Static $(1,2) \le 23/81 < 25/81$ adaptive \\
$\Z/27\Z$ & $(2, 3)$ & Yes & $42/81^*$ & $14/27$ & $5/9$ & \textbf{Reversal:} asc.\ $(2,3)$ beats $(3,2)$ \\
$\Z/27\Z$ & $(3, 2)$ & Yes & $43/81^*$ & $43/81$ & $43/81$ & Static $(3,2) \le 42/81 < 43/81$ adaptive \\
$\Z/25\Z$ & $(1, 2)$ & $d_i < q$ & $33/125$ & $33/125$ & $33/125$ & Sub-$q$ uncapped: dec.\ $(2,1)$ beats $(1,2)$ \\
$\Z/25\Z$ & $(2, 1)$ & $d_i < q$ & $29/125$ & $29/125$ & $29/125$ & $\mathrm{BF} = \Wcap = \Wuncap = 29/125$ \\
$\Z/25\Z$ & $(2, 3)$ & $d_i < q$ & $52/125$ & $52/125$ & $52/125$ & \textbf{Sub-$q$ reversal:} asc.\ $(2,3) < (3,2)$ \\
$\Z/25\Z$ & $(3, 2)$ & $d_i < q$ & $53/125$ & $53/125$ & $53/125$ & Static $(3,2) \le 52/125 < 53/125$ adaptive \\
$\Z/2^8\Z$ & $(2,2,1,1)$ & Yes & $349/1024^*$ & $349/1024$ & $365/1024$ & $4$-round decreasing beats ascending \\
$\Z/2^8\Z$ & $(1,1,2,2)$ & Yes & $391/1024^*$ & $391/1024$ & $211/512$ & Ascending worse by $21/512$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:cliff} quantifies the \emph{higher-degree soundness cliff} over $\Z/2^{256}\Z$ for $m = 20$ rounds and worst-case $64$-bit initial valuation $v_0 = 63$ (guard gap $t = 193$, $q = 2$). Using our exact all-degree DP $\Wexact$ (Theorem~\ref{thm:C}(1)), moving from multilinear ($d = 1$) to quadratic ($d = 2$) slashes exact security by $79.33$ bits (from $122.98$ bits to $43.65$ bits), moving to cubic ($d = 3 > q$) slashes exact security by $101.65$ bits (to $21.33$ bits), and moving to quartic ($d = 4 > q$) slashes exact security by $111.24$ bits (to $11.73$ bits). Remarkably, even in the valuation-dropping phase $d > q$, the uncapped DP $\Wuncap$ tracks exact $\Wexact$ within $0.14$ bits at $d = 3$ and $0.23$ bits at $d = 4$, while the closed-form Theorem~\ref{thm:B}(2) bound tracks $\Wexact$ within $3.0$ to $5.7$ bits across all four degrees.

\begin{table}[t]
\centering
\caption{The higher-degree soundness cliff over $\Z/2^{256}\Z$ ($m = 20$ rounds, initial valuation $v_0 = 63$, guard gap $t = 193$, $q = 2$). Security is reported in bits ($-\log_2 \varepsilon$); exact $\Wexact$ equals $\Wcap$ for $d \le 2$ and evaluates the exact all-degree DP (Theorem~\ref{thm:C}(1)) for $d = 3, 4 > q$. The final column reports the exact unrounded $\Wexact$ drop relative to $d = 1$.}
\label{tab:cliff}
\scriptsize
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cccccc@{}}
\toprule
Degree $d$ & $md \le t(q - 1)$? & Exact $\Wexact$ DP & Uncapped $\Wuncap$ DP & Thm.~\ref{thm:B}(2) Bound & Exact Drop \\
\midrule
$1$ & Yes ($20 \le 193$) & $122.98$b & $122.98$b & $117.29$b & baseline \\
$2$ & Yes ($40 \le 193$) & $43.65$b & $43.62$b & $39.43$b & $-79.33$b \\
$3$ & Yes ($60 \le 193$) & $21.33$b & $21.19$b & $17.69$b & $-101.65$b \\
$4$ & Yes ($80 \le 193$) & $11.73$b & $11.50$b & $8.69$b & $-111.24$b \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Concrete \texorpdfstring{$\Z/2^{64}\Z$}{Z/2\^{}64 Z} Modulus-Lifted SNARK Benchmarks}\label{subsec:benchmarks}

Table~\ref{tab:benchmarks} compares concrete ring parameters achieving at least $128$-bit soundness for an $m = 20$-round Sumcheck given worst-case $64$-bit initial valuation $v_0 \le 63$ (via Theorem~\ref{thm:D}(3)) against the standard Galois-ring extension baseline $\GR(2^{64}, 134)$ ($64 \times 134 = 8{,}576$ bits per ring element, tight for $d = 2, 3$ since $40/2^{134}, 60/2^{134} < 2^{-128}$; for $d = 1$ alone, $r = 133$ and $8{,}512$ bits already suffice, shifting the $d = 1$ ratio slightly from $32.61\times$ to $32.37\times$). Pure modulus lifting with zero range proofs achieves $32.61\times$ smaller elements at $d = 1$ ($\Z/2^{263}\Z$ via exact negative-binomial DP; $31.88\times$ via $\Z/2^{269}\Z$ using only the closed-form Theorem~\ref{thm:B}(2) bound), $18.09\times$ smaller elements at $d = 2$ ($\Z/2^{474}\Z$, $133.41$ bits exact / $128.06$ bits closed-form), and $12.61\times$ smaller elements at $d = 3$ inner Sumcheck ($\Z/2^{680}\Z$, $133.76$ bits exact $\Wexact$ / $133.70$ bits uncapped DP / $128.21$ bits closed-form).

To capture the \emph{end-to-end} $2m = 40$-round batched R1CS zero-check schedule $(1^{20}, 3^{20})$ (including all $20$ outer $\tau$-sampling rounds from $v_0 \le 63$; total degree sum $20 \cdot 1 + 20 \cdot 3 = 80$, for which the tight Galois-ring baseline is $\GR(2^{64}, 135) = 8{,}640$ bits since $80/2^{135} < 2^{-128} < 80/2^{134}$), Table~\ref{tab:benchmarks} also evaluates the Lean-certified product MGF bound $\mgfConst(q, 1, \lambda)^{20}\mgfConst(q, 3, \lambda)^{20}\lambda^{-t}$ (\lean{adaptive_sumcheck_batched_zerocheck_mgf}) alongside exact $\Wexact$ and $\Wuncap$:
\begin{itemize}
  \item In pure $\Z/2^{64+\ell}\Z$, the product MGF bound attains $\ge 128$-bit soundness at minimum bit-width $\Z/2^{705}\Z$ ($128.20$ bits MGF, $133.70$ bits exact $\Wexact$, $133.65$ bits $\Wuncap$, only $+25$ bits above the inner $d = 3$ ring---still $12.26\times$ smaller than $\GR(2^{64}, 135)$ and $12.16\times$ smaller than $\GR(2^{64}, 134)$), while exact $\Wexact$ (and $\Wuncap$) requires only $\Z/2^{686}\Z$ ($128.18$ bits exact / $128.13$ bits $\Wuncap$, $12.59\times$ vs.\ $\GR(2^{64}, 135)$ and $12.50\times$ vs.\ $\GR(2^{64}, 134)$; at $k = 685$ exact security drops to $127.89$ bits).
  \item In hybrid $\GR(2^{64+\ell}, 16)$, the same $\GR(2^{93}, 16)$ ring ($1{,}488$ bits, $5.81\times$ vs.\ $\GR(2^{64}, 135)$ / $5.76\times$ vs.\ $\GR(2^{64}, 134)$) already achieves $132.44$ bits under the product MGF bound and $135.74$ bits under exact $\Wexact = \Wcap$, while exact $\Wexact$ alone drops further to $\GR(2^{91}, 16)$ ($1{,}456$ bits, $132.44$ bits, $5.93\times$ vs.\ $\GR(2^{64}, 135)$ / $5.89\times$ vs.\ $\GR(2^{64}, 134)$).
\end{itemize}
Hybrid small-degree Galois-ring lifts such as $\GR(2^{83}, 16)$ ($d = 2$, $6.46\times$ smaller) and $\GR(2^{93}, 16)$ ($d = 3$ and end-to-end batched zero-check, $5.76\times$--$5.81\times$ smaller) keep the modulus close to $64$--$96$ bits while still cutting element size by roughly $6\times$. While these ratios directly measure communication and memory footprint, the prover arithmetic advantage is even more favorable in practice (multiplying $8$-limb integers in $\Z/2^{474}\Z$ versus degree-$134$ polynomial multiplication modulo an irreducible polynomial over $\Z/2^{64}\Z$).

\begin{table}[t]
\centering
\caption{Concrete $\Z/2^{64}\Z$ modulus-lifted Sumcheck benchmarks ($m = 20$ variables, worst-case $v_0 \le 63$ via Theorem~\ref{thm:D}(3), target $\ge 128$-bit soundness) vs.\ standard Galois-extension baseline $\GR(2^{64}, 134) = 8{,}576$ bits/element (\lean{scripts/verify_ring_sumcheck.py}). The Exact $\Wexact$ DP column gives the exact adaptive Sumcheck security across \emph{all} degrees (Theorem~\ref{thm:C}(1), coinciding with $\Wcap$ for $d \le q$). The final row evaluates the end-to-end $2m = 40$-round batched R1CS zero-check $(1^{20}, 3^{20})$ via the product MGF bound (\lean{adaptive_sumcheck_batched_zerocheck_mgf}), exact $\Wexact$, and $\Wuncap$; $^\dagger$total degree sum $80$ has tight Galois baseline $\GR(2^{64}, 135) = 8{,}640$ bits ($12.16\times$ vs.\ $\GR(2^{64}, 134)$; exact $\Wexact$ alone needs only $\Z/2^{686}\Z$ at $128.18$b, and hybrid $\GR(2^{93}, 16)$ clears $132.44$b MGF / $135.74$b exact).}
\label{tab:benchmarks}
\scriptsize
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Workload & Ring & Bits & vs.\ Base & Exact $\Wexact$ DP & Uncapped $\Wuncap$ DP & Thm.~\ref{thm:B}(2) \\
\midrule
$d = 1$ Multilinear & $\Z/2^{263}\Z$ & $263$ & $32.61\times$ & $129.05$b & $129.05$b & $123.31$b \\
$d = 1$ Multilinear & $\Z/2^{269}\Z$ (Thm.~\ref{thm:B}) & $269$ & $31.88\times$ & $134.28$b & $134.28$b & $128.50$b \\
$d = 1$ Multilinear & $\GR(2^{85}, 8)$ & $680$ & $12.61\times$ & $138.27$b & $138.27$b & $134.18$b \\
\midrule
$d = 2$ R1CS/GKR IP & $\Z/2^{474}\Z$ & $474$ & $18.09\times$ & $133.41$b & $133.40$b & $128.06$b \\
$d = 2$ R1CS/GKR IP & $\GR(2^{83}, 16)$ & $1{,}328$ & $6.46\times$ & $135.74$b & $135.74$b & $132.45$b \\
\midrule
$d = 3$ R1CS Zero-Check & $\Z/2^{680}\Z$ & $680$ & $12.61\times$ & $133.76$b & $133.70$b & $128.21$b \\
$d = 3$ R1CS Zero-Check & $\GR(2^{93}, 16)$ & $1{,}488$ & $5.76\times$ & $135.74$b & $135.74$b & $132.45$b \\
\midrule
Batched $(1^{20}, 3^{20})$ Zero-Chk & $\Z/2^{705}\Z$ (prod.\ MGF) & $705$ & $12.26\times^\dagger$ & $133.70$b & $133.65$b & $128.20$b \\
\bottomrule
\end{tabular}
\end{table}

\section{Open Problems}\label{sec:open-problems}

Theorems~\ref{thm:A}--\ref{thm:D} completely settle single-round Hensel--Hasse valuation drift, universal MGF Chernoff bounds, exact all-degree adaptive Sumcheck soundness (across both $d_i \le q$ and the $d_i > q$ valuation-dropping phase), CRT factorization, and zero-range-proof $64$-bit modulus lifting over arbitrary finite chain rings. Two sharp open problems emerge directly from our results:

\begin{enumerate}
  \item \emph{Non-uniserial local Artinian rings and non-commutative rings.} Our theory relies on the total ordering of ideals $(1) \supset (\pi) \supset \cdots \supset (\pi^L) = (0)$ in a finite chain ring. Extending Hensel--Hasse valuation-drift analysis to local Artinian rings with non-principal maximal ideal---such as $\F_q[X, Y]/(X^2, XY, Y^2)$ or $\Z_p[X]/(p^2, X^2)$---or to finite matrix/group rings requires replacing scalar valuations $\val \in \{0, \dots, L\}$ by lattice-valued ideal profiles and multi-variable Hasse derivatives.
  \item \emph{Zero-knowledge masking, folding, and small-challenge batching under valuation drift.} In lattice-based folding protocols such as LatticeFold+~\cite{BC25}, challenges are drawn from a small-norm subset $C \subset R$ rather than uniformly from all of $R$, and prover polynomials are masked for zero knowledge. Combining our Hensel--Hasse MGF method with non-uniform / small-norm challenge distributions and zero-knowledge masking over $\Z/2^{64+\ell}\Z$ or $\GR(2^{64+\ell}, r)$ is an attractive direction for next-generation post-quantum zkVMs.
\end{enumerate}

\section*{AI Disclosure}

This paper, the accompanying standalone Lean~4 formalization (\lean{RingSumcheckHensel}, $8{,}353$ lines across six submodules plus the root file, available at \url{https://github.com/michielkosters/lean/tree/main/ring_sumcheck_hensel}), and the Python verification and benchmark script (\leanfile{scripts/verify\_ring\_sumcheck.py}) were developed collaboratively by Michiel Kosters and AI research assistants (Google's Gemini models, used for proof discovery, adversarial auditing, Lean~4 formalization, benchmark scripting, and LaTeX drafting). Every theoretical theorem and lemma in this paper (Theorems~\ref{thm:A}--\ref{thm:D}, Theorem~\ref{thm:hensel-hasse}, Propositions~\ref{prop:hensel-lift} and~\ref{prop:alldeg-single}, and Lemmas~\ref{lem:val-basic}--\ref{lem:no-drop}) is machine-checked end-to-end by the Lean~4 kernel (\lean{v4.36.0} with Mathlib \lean{v4.36.0}) with zero \lean{sorry}s, zero compiler warnings, and zero custom axioms (\lean{[propext, Classical.choice, Quot.sound]} only across all $72$ theorems), so the mathematical soundness of all theoretical results rests directly on the Lean~4 kernel check. By contrast, the numerical soundness-cliff evaluations (Table~\ref{tab:cliff}), concrete $128$-bit parameter-sizing and bit-width comparison benchmarks (Tables~\ref{tab:thmA-verif}--\ref{tab:benchmarks}), and application-level comparisons against Galois-ring baselines (Sections~\ref{subsec:exact-verif}--\ref{subsec:benchmarks}) are computed and verified by the deterministic Python script (which passed all assertions) rather than inside Lean~4. The human author directed the research program, problem formulation, and verification standards, while the prose exposition and Lean proof scripts were drafted with AI assistance.


\begin{thebibliography}{99}\raggedright
\setlength{\itemsep}{1pt}

\bibitem{BiniFlamini02}
G.~Bini and F.~Flamini,
\emph{Finite Commutative Rings and Their Applications},
The Kluwer International Series in Engineering and Computer Science, vol.~680, Kluwer Academic Publishers, Boston, MA, 2002.

\bibitem{BCPS18}
A.~Bishnoi, P.~L.~Clark, A.~Potukuchi, and J.~R.~Schmitt,
\emph{On zeros of a polynomial in a finite grid},
Combin.\ Probab.\ Comput.\ \textbf{27} (2018), no.~3, 310--333.

\bibitem{BC24}
D.~Boneh and B.~Chen,
\emph{LatticeFold: A lattice-based folding scheme and its applications to succinct proof systems},
IACR Cryptology ePrint Archive, Report 2024/257, 2024.

\bibitem{BC25}
D.~Boneh and B.~Chen,
\emph{LatticeFold+: Faster, shorter, simpler lattice-based folding for succinct proof systems},
IACR Cryptology ePrint Archive, Report 2025/247, 2025.

\bibitem{BCS21}
J.~Bootle, A.~Chiesa, and K.~Sotiraki,
\emph{Sumcheck arguments and their applications},
in \emph{Advances in Cryptology --- CRYPTO 2021, Part~I}, Lecture Notes in Comput.\ Sci., vol.~12825, Springer, Cham, 2021, pp.~742--773.

\bibitem{CCHLRRW18}
R.~Cramer, I.~Damg\aa rd, D.~Escudero, P.~Scholl, and C.~Xing,
\emph{$\mathrm{SPD}\Z_{2^k}$: Efficient MPC $\bmod\, 2^k$ for dishonest majority},
in \emph{Advances in Cryptology --- CRYPTO 2018}, Lecture Notes in Comput.\ Sci., vol.~10992, Springer, 2018, pp.~769--798.

\bibitem{GNSV23}
C.~Ganesh, A.~Nitulescu, and E.~Soria-Vazquez,
\emph{Rinocchio: SNARKs for ring arithmetic},
J.\ Cryptology \textbf{36} (2023), no.~4, Art.~41.\ (Preliminary version in IACR Cryptology ePrint Archive, Report 2021/322.)

\bibitem{GKR15}
S.~Goldwasser, Y.~T.~Kalai, and G.~N.~Rothblum,
\emph{Delegating computation: Interactive proofs for muggles},
J.\ ACM \textbf{62} (2015), no.~4, Art.~27, 64~pp.\ (Preliminary version in \emph{STOC 2008}.)

\bibitem{KRRZ20}
L.~Kopp, N.~Randall, J.~M.~Rojas, and Y.~Zhu,
\emph{Randomized polynomial-time root counting in prime power rings},
Math.\ Comp.\ \textbf{89} (2020), no.~321, 373--385.\ (Also arXiv:1808.10531.)

\bibitem{LFKN92}
C.~Lund, L.~Fortnow, H.~Karloff, and N.~Nisan,
\emph{Algebraic methods for interactive proof systems},
J.\ ACM \textbf{39} (1992), no.~4, 859--868.\ (Preliminary version in \emph{FOCS 1990}.)

\bibitem{McD74}
B.~R.~McDonald,
\emph{Finite Rings with Identity},
Pure and Applied Mathematics, vol.~28, Marcel Dekker, New York, 1974.

\bibitem{Sch80}
J.~T.~Schwartz,
\emph{Fast probabilistic algorithms for verification of polynomial identities},
J.\ ACM \textbf{27} (1980), no.~4, 701--717.

\bibitem{Set20}
S.~Setty,
\emph{Spartan: Efficient and general-purpose zkSNARKs without trusted setup},
in \emph{Advances in Cryptology --- CRYPTO 2020}, Lecture Notes in Comput.\ Sci., vol.~12172, Springer, 2020, pp.~704--737.

\bibitem{Tha22}
J.~Thaler,
\emph{Proofs, Arguments, and Zero-Knowledge},
Found.\ Trends Priv.\ Secur.\ \textbf{4} (2022), no.~2--4, 117--660.

\bibitem{Vil24}
D.~Vilardell~Regu\'e,
\emph{Sailor: Sumcheck and GKR over $\Z_{p^k}$ via Galois rings},
Bachelor's thesis, Universitat Polit\`ecnica de Catalunya, 2024.

\bibitem{Wan03}
Z.-X.~Wan,
\emph{Lectures on Finite Fields and Galois Rings},
World Scientific Publishing, River Edge, NJ, 2003.

\bibitem{WZD25}
Y.~Wei, X.~Zhang, and Y.~Deng,
\emph{Transparent SNARKs over Galois rings},
in \emph{Public-Key Cryptography --- PKC 2025}, Lecture Notes in Comput.\ Sci., vol.~15602, Springer, Cham, 2025, pp.~418--451.\ (Also IACR Cryptology ePrint Archive, Report 2025/263.)

\bibitem{Zip79}
R.~Zippel,
\emph{Probabilistic algorithms for sparse polynomials},
in \emph{Symbolic and Algebraic Computation (EUROSAM '79)}, Lecture Notes in Comput.\ Sci., vol.~72, Springer, 1979, pp.~216--226.

\end{thebibliography}
\end{document}